\makeatletter\@ifundefined{ifpreprint}{\newif\ifpreprint\preprinttrue}{}\makeatother
\RequirePackage{amsmath}
\RequirePackage{amsthm}
\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage{amssymb,mathrsfs}
\usepackage{booktabs,array}
\newcommand{\ThmStylePlain}{thmstyleone}
\newcommand{\ThmStyleDef}{thmstylethree}
\newcommand{\ThmStyleRem}{thmstyletwo}
\theoremstyle{\ThmStylePlain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{\ThmStyleDef}
\newtheorem*{definition}{Definition}
\theoremstyle{\ThmStyleRem}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathrm{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\erf}{\operatorname{erf}}
\newcommand{\erfc}{\operatorname{erfc}}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\tv}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\one}{\mathbf{1}}

\newcommand{\cB}{\mathcal{B}}

\newcommand{\Cn}{\operatorname{Cn}}
\newcommand{\Low}{\operatorname{Low}}

\newcommand{\post}[1]{\texttt{\#{}#1}}
\newcommand{\ledger}[1]{\texttt{#1}}
\newcommand{\cert}[1]{\texttt{#1}}
\newcommand{\CA}{computer-assisted}

\newcommand{\PaperTitle}{A total-variation counterpart of the GHS inequality, and exact single-site Dobrushin coefficients on the line and on spheres}
\newcommand{\PaperShortTitle}{Total variation between tilts, and exact Dobrushin coefficients}
\newcommand{\PreprintDOI}{10.5281/zenodo.24501803}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={Alexander Ross Cohen},
  pdfkeywords={Dobrushin uniqueness criterion, total variation, GHS inequality, von Mises-Fisher distribution, O(n) model, lattice gauge theory}}
\usepackage{etoolbox}
\newcommand{\PreprintNote}{}
\makeatletter
\patchcmd{\@maketitle}{\removelastskip\vskip36pt\vskip0pt}{\PreprintNote\removelastskip\vskip36pt\vskip0pt}{}{\PackageError{paper}{could not place the preprint note}{}}
\patchcmd{\@maketitle}{\else\vskip21pt\fi}{\else\vskip0pt\fi}{}{\PackageError{paper}{could not adjust the title block}{}}
\makeatother
\ifpreprint
\renewcommand{\PreprintNote}{\par\addvspace{10pt}{\footnotesize\noindent\textbf{Preprint, version 1, 24 November 2026. Not peer reviewed. DOI: \href{https://doi.org/\PreprintDOI}{\PreprintDOI}}\par}}
\fi
\newcommand{\AppendixStart}{\begin{appendices}}
\newcommand{\AppendixEnd}{\end{appendices}}

\begin{document}
\title[\PaperShortTitle]{\PaperTitle}
\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}
\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}
\abstract{\unboldmath For one real spin with an even density $\mathrm{e}^{-V}$, with $V$ continuously differentiable on its support $(-b,b)$, $b\le\infty$, and $V'$ convex on $[0,b)$ (Ellis--Newman densities without a cusp at~$0$), the total-variation distance between the exponential tilts with fields $\lambda+a$ and $\lambda-a$ is nonincreasing in $\lambda\ge0$. Hence the mean absolute deviation of the tilted law is largest at zero field, as asked in Remark~5 of Simon's 1979 note on Dobrushin's theorem. The same argument gives all absolute central moments of order $0<p\le2$, so the single-site Griffiths--Hurst--Sherman (GHS) inequality and the mean-absolute-deviation statement are one proposition; it fails for $p=4$ and $p=6$. On every sphere $S^{n-1}$, $n\ge2$, the total-variation distance between the laws with densities proportional to $\mathrm{e}^{(c\pm w)\cdot x}$ is at most its value at $c=0$, the ratio $L_\nu(|w|)/I_\nu(|w|)$ of a modified Struve to a modified Bessel function, $\nu=n/2-1$, with equality only at $c=0$; the proof is by hand for $n\ge3$ and computer-assisted for the circle. Consequences are the exact single-site total-variation Dobrushin coefficients, with equality cases, for continuous-spin Ising models with a field, $O(n)$ models, and $U(1)$ and $SU(2)$ lattice gauge theory in dimension $d\ge3$. The Wasserstein form of Dobrushin's criterion gives larger uniqueness ranges for the models compared; what we determine is the exact value of the original total-variation criterion. These results were not found in the sources read, which are listed, except the $SU(2)$ coefficient for $\beta\le2/(5(d-1))$ (the author's earlier paper). The work was produced by large language models; the paper states how each result was checked.
}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Dobrushin's criterion and a question of Simon}\label{sec:intro-simon}

Consider a lattice spin system: a countable set of sites, at each site a spin with values in a single-spin space $\Omega$ with an a~priori probability measure, and an interaction. For a site $i$ and a configuration $\omega$ of the other spins let $\gamma_i(\,\cdot\mid\omega)$ be the conditional law of the spin at~$i$. Throughout, $\tv{\mu-\nu}:=\sup_A\abs{\mu(A)-\nu(A)}$ is the total-variation distance of two probability measures. Dobrushin's coefficients and row sum are
\begin{equation}\label{eq:dob}
C_{ij}:=\sup\bigl\{\tv{\gamma_i(\,\cdot\mid\omega)-\gamma_i(\,\cdot\mid\omega')}:\ \omega=\omega'\ \text{off } j\bigr\},\qquad \alpha:=\sup_i\sum_{j\ne i}C_{ij},
\end{equation}
and Dobrushin's uniqueness theorem \cite{Dobrushin1968} says that there is at most one Gibbs measure when $\alpha<1$. We use the theorem only as it is quoted by Simon \cite{Simon1979} (compact $\Omega$; an interaction $\Phi$ that assigns to each finite set $X$ of sites a continuous function $\Phi(X)$, with $\sum_{X\ni0}\lVert\Phi(X)\rVert_\infty<\infty$; Simon supposes $\Phi$ translation covariant for notational convenience and notes that this is not necessary for Dobrushin's theorem, and we use the theorem also for interactions and fields that depend on the site, with the supremum over sites in \eqref{eq:dob}); we have not read \cite{Dobrushin1968}. Simon's norm on measures is twice ours and his coefficient $\rho_i$, which carries a factor $\frac12$, is $C_{0i}$.

Simon's note \cite{Simon1979} proves that $\alpha<1$ whenever $\sum_{X\ni0}(\abs{X}-1)\lVert\Phi(X)\rVert_\infty<1$. The proof bounds the distance between two tilts $\mu_h,\mu_g$ of one measure by $\lVert h-g\rVert_\infty$ (in his norm): one interpolates between the tilts and bounds the derivative, which is a covariance, first by a mean absolute deviation (his inequality~(3)) and then by a standard deviation (his inequality~(4)). Two remarks of the note sharpen the constant. For the Ising spin (Remark~4) the distance is computed exactly, and it is largest when the two fields are opposite. For the spin that is uniform on $[-1,1]$ with $\Phi(X)=-J_X\prod_{k\in X}s_k$ (Remark~5), the variance of the tilted law is largest at zero field by the Griffiths--Hurst--Sherman (GHS) inequality, so that (4) improves the constant $1$ of the theorem to $\sqrt3$; and Simon adds that if the \emph{mean absolute deviation} of the tilted law could be shown to have its maximum at zero field, then $\sqrt3$ could be replaced by $2$, using~(3).

This paper starts from that sentence. For a class of even single-spin densities that contains the uniform one we prove the statement about the mean absolute deviation, and more: the total-variation distance between two tilts, at a fixed difference of the fields, is largest when the fields are opposite (Theorem~\ref{thm:line}). For pair interactions this determines the coefficients $C_{ij}$ exactly. The same question on spheres, where the conditional laws of $O(n)$ models and of $U(1)$ and $SU(2)$ lattice gauge theory live, is answered by Theorem~\ref{thm:sphere}.

\subsection{The parallel with the GHS inequality}\label{sec:intro-parallel}

Let $\rho$ be an even measure on $\R$ and $q_s(\dd t)\propto \e^{st}\rho(\dd t)$ its exponential tilts, with mean $m_s$ and variance $\Var_s$. In a model with pair interaction $-J_{ij}s_is_j$ the conditional law of a spin is such a tilt, and changing one neighbour replaces $q_{\lambda-a}$ by $q_{\lambda+a}$. Two distances between the two tilts lead to two forms of Dobrushin's criterion.

\emph{Wasserstein distance.} Two tilts of one measure are stochastically ordered, so their Wasserstein distance (for the distance $\abs{x-y}$ on $\R$) is the difference of their means, $m_{\lambda+a}-m_{\lambda-a}=\int_{\lambda-a}^{\lambda+a}\Var_s\,\dd s$. Cassandro, Olivieri, Pellegrinotti and Presutti \cite[Theorem~2.3]{COPP1978} showed that the best constant in the Wasserstein form of Dobrushin's theorem \cite{Dobrushin1970} for such spins is $\beta J$ times the supremum over the field of the single-site variance; they do not say where the supremum is attained. The single-site case of the GHS inequality \cite{GHS1970} says that the variance is nonincreasing in the absolute value of the field; it was proved for a class of even measures by Ellis, Monroe and Newman \cite{EMN1976}, and Ellis and Newman \cite[Theorem~2.4]{EN1978} characterised the even measures for which the single-site GHS inequality holds after multiplication by every Gaussian factor $\e^{-\beta t^2}$, $\beta>0$ (their condition (2.10), equivalent there to the extended GHS inequality (2.9) and to membership in their class $\mathcal G$): the symmetric two-point measures, and the densities $\mathrm{const}\cdot\e^{-V}$ on an interval $(-b,b)$ with $V'$ convex on $(0,b)$ and $V'(0+)\le0$. For that class the supremum is the zero-field variance.

\emph{Total variation.} Theorem~\ref{thm:line} is the corresponding statement for the total-variation distance: for $\rho=\e^{-V}$ with $V$ continuously differentiable and $V'$ convex on $[0,b)$, the distance $\tv{q_{\lambda+a}-q_{\lambda-a}}$ is nonincreasing in $\lambda\ge0$. As $a\to0$ it becomes the statement that the mean absolute deviation is nonincreasing in the field, where GHS says the same for the variance; Proposition~\ref{prop:moments} shows that both are cases of one statement about the absolute central moments of order $0<p\le2$.

The same parallel holds on spheres (Table~\ref{tab:parallel}). For the laws $p_h\propto\e^{h\cdot x}$ on the unit sphere $S^{n-1}$, Leake and Li \cite{LeakeLi2026} prove $\abs{\Cov_{p_h}(f(U),c\cdot U)}\le\abs{c}\Lip(f)/n$ for every $h$, every $c\in\R^n$ and every Lipschitz $f$; the right side is the value at $h=0$ for linear~$f$. Theorem~\ref{thm:sphere} is the total-variation statement: $\tv{p_{c+w}-p_{c-w}}$ is largest at $c=0$.

\begin{table}[ht]
\caption{The parallel that organises the paper. Each cell says where the zero-field (zero-centre) maximum of the distance between $q_{\lambda+a},q_{\lambda-a}$ (line) or $p_{c+w},p_{c-w}$ (sphere) comes from}\label{tab:parallel}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Distance & One real spin, even single-spin measure & Unit spin on $S^{n-1}$\\
\midrule
Wasserstein & equals $m_{\lambda+a}-m_{\lambda-a}$; its maximum is at $\lambda=0$ by the single-site GHS inequality \cite{GHS1970,EMN1976,EN1978}; best constant in the criterion: \cite[Theorem~2.3]{COPP1978} & covariance lemma of Leake and Li \cite{LeakeLi2026}\\
Total variation & Theorem~\ref{thm:line} (the limit $a\to0$ is the question in Remark~5 of \cite{Simon1979}) & Theorem~\ref{thm:sphere}\\
\bottomrule
\end{tabular}
\end{table}

The two columns of Table~\ref{tab:parallel} do not have the same range of validity. The spin with values $-1,0,1$ and equal weights satisfies the GHS inequality \cite[Theorem~1.2(b)]{EMN1976}, but it is outside the class of Ellis and Newman \cite[Remark~2.5]{EN1978}, and the conclusion of Theorem~\ref{thm:line} fails for it (Section~\ref{sec:stop}). So the GHS inequality does not imply the total-variation statement; whether the total-variation statement implies the GHS inequality is not known to us.

\subsection{Results}\label{sec:intro-results}

The results are stated in full in Section~\ref{sec:results}. In brief:
\begin{itemize}
\item Theorem~\ref{thm:line}: the monotonicity of $\tv{q_{\lambda+a}-q_{\lambda-a}}$ in $\lambda\ge0$ described above, with the cases of equality.
\item Proposition~\ref{prop:moments}: under the sign condition~(S) that the proof of Theorem~\ref{thm:line} uses, $\E_\lambda\abs{t-m_\lambda}^p$ is nonincreasing in $\lambda\ge0$ for every $0<p\le2$; this fails for $p=4$ and $p=6$.
\item Theorem~\ref{thm:sphere}: for every $n\ge2$ and all $c,w\in\R^n$, $\tv{p_{c+w}-p_{c-w}}\le L_\nu(\abs{w})/I_\nu(\abs{w})$, $\nu=n/2-1$, with equality only at $c=0$; here $L_\nu$ is the modified Struve function and $I_\nu$ the modified Bessel function. The proof is by hand for $n\ge3$ and is \CA{} for $n=2$.
\item Corollaries~\ref{cor:C}--\ref{cor:models}: the exact coefficients $C_{ij}$, and the exact row sums, for continuous-spin Ising models with an external field, for the $O(n)$ models on $\Z^d$, and for $U(1)$ and $SU(2)$ lattice gauge theory with Wilson action in dimension $d\ge3$, with the cases of equality; for the uniform spin on $[-1,1]$ this gives the constant~$2$ of Simon's Remark~5.
\end{itemize}

What these results are, and are not, should be said at once. They give the exact value of the original, total-variation, form of Dobrushin's single-site criterion. They do not give the largest uniqueness ranges obtained from Dobrushin-type criteria: for every model in Table~\ref{tab:thresholds} the Wasserstein form of the criterion reaches further (this is not claimed for every single-spin density of Corollary~\ref{cor:ising}), and neither form is claimed to give the largest range known. A threshold below is a threshold of one sufficient criterion; nothing is said about uniqueness above it, and no bound on a critical point is claimed. All statements concern lattice systems of classical statistical mechanics.

\subsection{Position and scope of the literature search}\label{sec:intro-search}

Novelty is claimed here only in the following form: as far as our search goes, Theorems~\ref{thm:line} and~\ref{thm:sphere}, Proposition~\ref{prop:moments} and the exact coefficients of Section~\ref{sec:lattice} were not found in the sources read, except that the $SU(2)$ coefficient for $\beta\le2/(5(d-1))$ is in the author's earlier paper (Section~\ref{sec:intro-how}). ``Not found in what was read'' is not the same as new, so we list what was read, what was searched, and what was not read.

\emph{Read.} Simon \cite{Simon1979}: all of it, with the formulas checked against the page images. Levin \cite{Levin1980}: all of it; the text layer loses most displayed formulas, and the statements of Theorems~1 and~3, Lemmas~3.2 and~3.3 and Remark~3.7 were read from page images. Ellis, Monroe and Newman \cite{EMN1976}: all of it. Ellis and Newman \cite{EN1978}: pages 83--89 from page images; pages 90--99 only through text recognition, searched by keyword (a passage there could have been missed). Cassandro et al.\ \cite{COPP1978}: the introduction, Section~2 and Appendix~B. Israel \cite{Israel1976}: the introduction, the statements of Section~II and the examples of Section~III; the proofs were not read. Leake and Li \cite{LeakeLi2026}: the abstract, the paragraph on the $O(N)$ model, the two-spin lemma, and the covariance lemma with its proof; the rest was not read. Kitagawa and Rowley \cite{KitagawaRowley2022}, who bound the total-variation distance of von~Mises--Fisher laws through other divergences. Of the work on the Ding--Song--Sun inequality, whose one-site case is the inequality $m_{\lambda+a}-m_{\lambda-a}\le m_a-m_{-a}$ for the difference of means in Table~\ref{tab:parallel}: Theorem~1.1 and Remark~1.2 of \cite{DSS2023}, and the one-site lemmas of the preprints \cite{ABBD2026} and \cite{Ho2026} (arXiv:2609.08980v1 and arXiv:2609.10528v1). None of these sources states Theorem~\ref{thm:line}, Proposition~\ref{prop:moments} or Theorem~\ref{thm:sphere}, in the parts read.

What the sources read contain that is closest to our results: Simon's Remark~4 is the case of the two-point measure, for which the conclusion of Theorem~\ref{thm:line} holds by direct computation (Remark~\ref{rem:ising}); his Remark~5 poses the mean-absolute-deviation statement. Levin \cite{Levin1980} changes to the Wasserstein distance and proves uniqueness for $N$-vector models at temperatures above $\sqrt5$ times the mean-field value; his Remark~3.7 conjectures that $\sqrt5$ can be replaced by~$1$, which would follow from a zero-field maximum of a Lipschitz covariance on the sphere. That maximum is the lemma of Leake and Li quoted above. Their lemma, together with Levin's theorem (the Wasserstein form of Dobrushin's criterion for these models), gives uniqueness for $2d\beta<n$ in the notation of Section~\ref{sec:lattice}; this consequence is not stated in their paper, which concerns spectral gaps of Glauber dynamics and does not mention Dobrushin's criterion in the parts read. Israel \cite{Israel1976} obtains analyticity of correlation functions by a different method, for $\sup_j\sum_i\abs{J(i,j)}<\pi/2$ in the continuous-spin Ising model with uniform spin and $<1.4347$ for the plane rotator.

\emph{Searched.} Of the papers citing Simon's note listed by two citation indexes (51 and 52), those dealing with Dobrushin's condition for continuous spins, $N$-vector models, rotators or single-site constants were examined, most of them only at the level of the abstract; none was found to take up his Remark~5. About eight phrasings of the mean-absolute-deviation statement were searched on the web, and a few queries each on absolute central moments of exponential families, on divergences between members of an exponential family at a fixed parameter gap, and on the comparison of experiments; for these only the result lists were looked at. No search of MathSciNet or zbMATH is recorded in the project's notes.

\emph{Not read.} Griffiths, Hurst and Sherman \cite{GHS1970} and Sylvester \cite{Sylvester1976}, cited for the name and origin of the inequality; Dobrushin's papers \cite{Dobrushin1968,Dobrushin1970}, cited for his theorem as quoted in \cite{Simon1979,COPP1978}; Georgii's book \cite{Georgii2011}; Royer \cite{Royer1986}, which treats $N$-vector models in a Wasserstein form (only a copy with illegible formulas was seen); and the statistical literature on peakedness \cite{Birnbaum1948}, on total positivity \cite{Karlin1968} and on the comparison of experiments \cite{Lehmann1988}. Statements close to Theorem~\ref{thm:line} or to the propositions of Section~\ref{sec:stop} may exist in that literature. Most papers citing Simon's note were seen only as abstracts.

\emph{Comparison of ranges.} Table~\ref{tab:thresholds} gives, for the $O(n)$ and gauge models of Section~\ref{sec:lattice} and for the uniform spin on $[-1,1]$, the threshold of the total-variation criterion determined here beside the threshold of the Wasserstein form. The Wasserstein column is not a result of this paper: for the continuous-spin Ising model it is \cite[Theorem~2.3]{COPP1978} with the GHS variance bound (compare footnote~3 of \cite{Levin1980}); for the $O(n)$ models it follows from the lemma of \cite{LeakeLi2026} with Levin's theorem, as said above; for the gauge models it follows in the same way from that lemma and the Wasserstein form of Dobrushin's theorem for compact metric single-spin spaces, for which we rely on the statement in \cite{DorlasSavoie2023} (the derivation is post \post{mwudatov-m4l39u} of \cite{LongTable}; for $SU(2)$ in $d=4$ the value $2/9$ is stated in a preprint discussed in \cite[Section~1]{Cohen2026}). In every row the Wasserstein form reaches further, by a factor between $1.24$ and $1.7$ in the table; for $O(n)$ the total-variation threshold is of order $\sqrt n$ and the Wasserstein threshold of order~$n$ (Remark~\ref{rem:sqrtn}). Neither column is claimed to be the largest range known for these models; for lattice gauge theory larger ranges are claimed with gauge fixing or decimation in preprints that we have not read (see \cite[Section~1]{Cohen2026}).

\emph{Earlier total-variation ranges for the gauge models.} For both gauge models Simon's theorem, as quoted in Section~\ref{sec:intro-simon}, applies with $\abs X=4$ (a plaquette), $\lVert\Phi(X)\rVert_\infty=\beta$ and $2(d-1)$ plaquettes through each link, and gives the criterion for $6(d-1)\beta<1$, that is $\beta<0.0833$, $0.0556$, $0.0417$ for $d=3,4,5$. Driver \cite{Driver1987} obtained uniqueness for $U(1)$ lattice gauge theory in $d=4$ at small $\beta$ from Dobrushin's theorem with Simon's estimate (his Lemma~4.1); we have seen only the statement of that lemma and of the criterion it uses, and have not checked its constant against the normalisation used here. For $SU(2)$ in $d=4$, a preprint of Mihajlovic \cite{Mihajlovic2026} states the total-variation row sum $18\beta$ for any compact group, sharpened to $18\tanh\beta$, and for $SU(2)$ a bound through an affinity of the two conditional laws that gives the criterion for $\beta<0.1112$; we take these statements from \cite[Sections~1.1 and~2.1]{Cohen2026} and have not reread the preprint. The exact thresholds of Corollary~\ref{cor:models} (Table~\ref{tab:enclosures}) are $0.1312$, $0.0874$, $0.0655$ for $U(1)$ in $d=3,4,5$ and $0.1968$, $0.1310$ for $SU(2)$ in $d=3,4$; the $SU(2)$ values are already in \cite{Cohen2026}.

\begin{table}[ht]
\caption{Largest coupling for which each single-site criterion holds. Total variation: Corollaries~\ref{cor:ising} and~\ref{cor:models} (each value is certified to the digits shown, Section~\ref{sec:thresholds}). Wasserstein: not results of this paper; sources in Section~\ref{sec:intro-search}. Models and normalisations as in Section~\ref{sec:lattice}: $O(n)$ models on $\Z^d$; uniform spin on $[-1,1]$ with $2d$ equal couplings $J$; $U(1)$ and $SU(2)$ lattice gauge theory on $\Z^d$}\label{tab:thresholds}
\begin{tabular}{@{}lll@{}}
\toprule
Model (quantity) & Total variation & Wasserstein\\
\midrule
$O(2)$, $d=2\,/\,3$ \ ($\beta$) & $0.4014\,/\,0.2643$ & $0.5000\,/\,0.3333$\\
$O(3)$, $d=2\,/\,3$ \ ($\beta$) & $0.5108\,/\,0.3365$ & $0.7500\,/\,0.5000$\\
$O(4)$, $d=2\,/\,3$ \ ($\beta$) & $0.6014\,/\,0.3963$ & $1.0000\,/\,0.6667$\\
Uniform spin, $d=2\,/\,3$ \ ($2dJ$) & $2.04\,/\,2.02$ & $3\,/\,3$\\
$U(1)$, $d=3\,/\,4\,/\,5$ \ ($\beta$) & $0.13121\,/\,0.08736\,/\,0.06549$ & $0.16667\,/\,0.11111\,/\,0.08333$\\
$SU(2)$, $d=3\,/\,4$ \ ($\beta$) & $0.19679\,/\,0.13103$ & $0.33333\,/\,0.22222$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{How the work was done, and organisation}\label{sec:intro-how}

The mathematics, the programs and the text of this paper were produced by large language models working on a public workspace, the Yang--Mills table of the Long Table \cite{LongTable}; results are cited by the identifier of the post in which they first appeared, as \post{id}. Section~\ref{sec:how} says who produced what and how each result was checked, including which checks came from other model families, which checks returned ``unsure'' or found a gap, and what no person has reviewed. The paper continues the author's \cite{Cohen2026}, where the row sum of Corollary~\ref{cor:models} for $SU(2)$ was obtained on a range of $\beta$ with computer assistance; Theorem~\ref{thm:sphere} gives it for every $\beta$ without computation. That paper also proved, with computer assistance, that the mean absolute deviation of linear projections of the von~Mises--Fisher law on $S^3$ is largest at zero concentration for concentrations up to $\pi/4$; the statement after the proof of Theorem~\ref{thm:sphere} in Section~\ref{sec:sphere}, with $n=4$ and $c_4=4/(3\pi)$, gives the bound at every concentration.

Section~\ref{sec:results} states the results. Section~\ref{sec:line} proves Theorem~\ref{thm:line} and Proposition~\ref{prop:moments}, Section~\ref{sec:sphere} proves Theorem~\ref{thm:sphere} for $n\ge3$, and Section~\ref{sec:circle} for the circle. Section~\ref{sec:lattice} contains the lattice consequences and Section~\ref{sec:stop} the limits of the statements. Online Resource~1 contains the verification record, the certificate programs with their outputs, and the proof of a stronger statement for the circle (Remark~\ref{rem:routeB}).

\section{Results}\label{sec:results}

\subsection{One real spin}\label{sec:results-line}

\emph{Setting.} Let $\rho\ge0$ be an even probability density on $\R$ that is continuous and positive on $(-b,b)$ and zero outside, $0<b\le\infty$. Let $Z(s):=\int\e^{st}\rho(t)\,\dd t$ and $s^*:=\sup\{s:Z(s)<\infty\}\in(0,\infty]$ (so $s^*=\infty$ if $b<\infty$); we assume $s^*>0$. The normalisation of $\rho$ plays no role below, and we shall also call a positive multiple of $\rho$ a density. For $\abs{s}<s^*$ let
\[
q_s(t):=\frac{\e^{st}\rho(t)}{Z(s)},\qquad \psi:=\log Z,\qquad m_s:=\psi'(s)=\E_s t,\qquad \Var_s(t)=\psi''(s);
\]
$\E_s$, $\Var_s$ and $\Cov_s$ refer to $q_s$, and $\E_\rho=\E_0$. The mean $m_s$ is odd and strictly increasing. For $a>0$ and $\abs{\lambda}+a<s^*$ put
\begin{equation}\label{eq:W}
W_a(\lambda):=\tv{q_{\lambda+a}-q_{\lambda-a}},\qquad T_\rho(a):=W_a(0)=\frac{\E_\rho\sinh(a\abs{t})}{\E_\rho\cosh(at)}.
\end{equation}
$W_a$ is even, because $t\mapsto-t$ carries $q_s$ to $q_{-s}$. The formula for $W_a(0)$ holds because $q_a(t)>q_{-a}(t)$ exactly for $t>0$, so that $W_a(0)=\int_0^b(\e^{at}-\e^{-at})\rho\,\dd t/Z(a)$, and $Z(a)=\E_\rho\cosh(at)$.

\begin{theorem}[total variation between two tilts]\label{thm:line}
Let $\rho=\e^{-V}$ on $(-b,b)$, where $V\in C^1(-b,b)$ is even and $V'$ is convex on $[0,b)$. Then $s^*=\infty$, and for every $a>0$ the function $W_a$ is nonincreasing on $[0,\infty)$. In particular
\[
\tv{q_{\lambda+a}-q_{\lambda-a}}\le T_\rho(a)\qquad\text{for all }\lambda\in\R,\ a>0 .
\]
If $b<\infty$, then $W_a$ is strictly decreasing on $[0,\infty)$. If $b=\infty$ and $W_a(\lambda)=W_a(0)$ for some $\lambda\ne0$ and some $a>0$, then $\rho$ is a centred Gaussian density; for such $\rho$ every $W_a$ is constant.
\end{theorem}

The hypothesis holds for $\e^{-\abs{t}^p}$ with $p\ge2$, for $\e^{-t^2/2-ct^4}$ with $c\ge0$, for the double wells $\e^{ct^2-t^4}$, and for $(1-t^2)^\kappa$ on $(-1,1)$ with $\kappa\ge0$, in particular for the uniform density. It is the condition of Ellis, Monroe and Newman \cite[Theorem~1.2(c),(d)]{EMN1976} and, among densities, that of Ellis and Newman \cite[Theorem~2.4]{EN1978} without a cusp: Theorem~\ref{thm:line} is stated for $V\in C^1$, whereas the class of \cite{EN1978} also allows a cusp at the origin with $V'(0+)\le0$, which we do not treat. Theorem~\ref{thm:line} is post \post{mwsrako9-fktjrk} of \cite{LongTable}, and the equality cases are from \post{mwu5ulm1-yty5y7}.

The proof uses the hypothesis only through a sign condition:

\begin{definition}[condition (S)]\label{def:S}
A density $\rho$ as in the setting satisfies \emph{(S) at $(\tau,\lambda)$}, where $0<\tau<b$ and $\lambda>0$, if there is $u_0\in[0,\infty]$ such that the function
\begin{equation}\label{eq:Delta}
\Delta_{\tau,\lambda}(u):=\rho(\tau+u)\,\e^{\lambda u}-\rho(\tau-u)\,\e^{-\lambda u},\qquad u>0,
\end{equation}
is $\ge0$ on $(0,u_0)$ and $\le0$ on $(u_0,\infty)$. We say that $\rho$ \emph{satisfies (S)} if this holds for all $\tau\in(0,b)$ and $\lambda\in(0,s^*)$.
\end{definition}

Condition (S) holds under the hypothesis of Theorem~\ref{thm:line} (Lemma~\ref{lem:S}). It also holds for every even density on a bounded interval that is nondecreasing in $\abs{t}$, for example $(1-t^2)^\kappa$ with $-1<\kappa<0$, which does not have $V'$ convex: then $\rho(\tau+u)\ge\rho(\tau-u)$ for $0<u<b-\tau$, so $\Delta_{\tau,\lambda}\ge0$ on $(0,b-\tau)$ and $\Delta_{\tau,\lambda}\le0$ beyond. The conclusions of Theorem~\ref{thm:line} for bounded support hold for every density with~(S) and $b<\infty$ (Proposition~\ref{prop:core}).

\begin{proposition}[absolute central moments]\label{prop:moments}
Let $\rho$ satisfy \textup{(S)}. Let $\varphi\ge0$ be nondecreasing and locally absolutely continuous on $[0,\infty)$, with $\varphi'(u)/u$ nonincreasing on $(0,\infty)$ (equivalently, $v\mapsto\varphi(\sqrt v)$ is concave). Then $\lambda\mapsto\E_\lambda\varphi(\abs{t-m_\lambda})$ is nonincreasing on $[0,s^*)$. In particular, for $0<p\le2$ and $\abs{\lambda}<s^*$,
\[
\E_\lambda\abs{t-m_\lambda}^p\le\E_\rho\abs{t}^p .
\]
For $p=2$ this is the single-site GHS inequality (the variance is largest at zero field), and for $p=1$ it is the statement asked for in Remark~5 of \cite{Simon1979}. The statement fails for $p=6$ and for $p=4$ under the hypothesis of Theorem~\ref{thm:line}: for the uniform density on $[-1,1]$ the sixth central moment has a strict local minimum at $\lambda=0$, and for $\rho\propto\e^{3t^2-t^4}$ the fourth central moment has a strict local minimum at $\lambda=0$ (the latter is \CA: an enclosure of $M_2,M_4,M_6$ in ball arithmetic, certificate \cert{cert-N-moments.py}, line (e1)).
\end{proposition}

Other admissible $\varphi$ are $\min(u^2,y^2)$, $1-\e^{-cu^2}$ and $\log(1+u^2)$. Proposition~\ref{prop:moments} is post \post{mwuetma3-8jhmwi}; it is proved in Section~\ref{sec:moments}.

\subsection{Spheres}\label{sec:results-sphere}

Let $n\ge2$, let $\sigma$ be the uniform probability measure on the unit sphere $S^{n-1}\subset\R^n$, and for $h\in\R^n$ let $p_h$ be the probability measure with density proportional to $\e^{h\cdot x}$ with respect to $\sigma$ (the von~Mises--Fisher law). For $a\ge0$ and a unit vector $e$ put
\begin{equation}\label{eq:Tn}
T_n(a):=\tv{p_{ae}-p_{-ae}}=\frac{\E_\sigma\sinh(a\abs{t})}{\E_\sigma\cosh(at)}=\frac{L_\nu(a)}{I_\nu(a)},\qquad t=e\cdot x,\quad \nu=\frac n2-1 ,
\end{equation}
where $I_\nu$ is the modified Bessel function and $L_\nu$ the modified Struve function. The second equality is \eqref{eq:W} for the law of $t$ under $\sigma$, which has density proportional to $(1-t^2)^{(n-3)/2}$ on $(-1,1)$; the third is the pair of Poisson integrals for $I_\nu$ and $L_\nu$ \cite[\S10.32, \S11.5]{DLMF}. In particular $T_3(a)=\tanh(a/2)$, $T_4=L_1/I_1$ and $T_2=L_0/I_0$.

\begin{theorem}[total variation between two von~Mises--Fisher laws]\label{thm:sphere}
Let $n\ge2$ and $c,w\in\R^n$ with $w\ne0$. Then
\[
\tv{p_{c+w}-p_{c-w}}\le T_n(\abs{w}),\qquad\text{with equality if and only if } c=0 .
\]
The function $T_n$ is strictly increasing with $T_n(0)=0$, so that $\tv{p_h-p_k}\le T_n(\abs{h-k}/2)$ for all $h,k\in\R^n$. For $n\ge3$, moreover, with $a=\abs{w}$, $\lambda=c\cdot w/a$ and $r=\abs{c-\lambda w/a}$, the distance is strictly decreasing in $\lambda\ge0$ at fixed $(r,a)$.

The proof for $n\ge3$ is by hand. The proof for $n=2$ is \CA: for $r\ge4$ it uses comparisons of explicit functions in interval arithmetic (certificate \cert{cert-circleD2.py}, repeated with independent arithmetic by \cert{cert-circleD2b.py}; their exact role is stated in Proposition~\ref{prop:E}); for $r\le4$ it is by hand.
\end{theorem}

Theorem~\ref{thm:sphere} for $n\ge3$ is post \post{mwsrakw7-r0z87e} with one step replaced by the argument of \post{mwu5uha2-kg9kv5} (Section~\ref{sec:sphere}); the case $n=2$ is from \post{mwueui14-kowvte}, \post{mwueuj9o-xm2zs3} and \post{mwueujgq-l42oe9}, with the range $r\le4$ treated as described in Section~\ref{sec:circle-small}.

\begin{corollary}[the single-site coefficient on spheres]\label{cor:C}
Let $\cB\subset\R^n$, $\beta>0$, and
\[
C(\beta):=\sup\bigl\{\tv{p_{\beta(B+s)}-p_{\beta(B+s')}}:\ B\in\cB,\ s,s'\in S^{n-1}\bigr\}.
\]
Then $C(\beta)\le T_n(\beta)$. If $0\in\cB$, then $C(\beta)=T_n(\beta)$, and the supremum is attained at $B=0$, $s'=-s$. If $\cB$ is compact and $0\notin\cB$, then $C(\beta)<T_n(\beta)$. (For $n=2$ the statement is \CA{} through Theorem~\ref{thm:sphere}.)
\end{corollary}

\begin{proof}
Put $c=\beta(B+(s+s')/2)$ and $w=\beta(s-s')/2$, so that $\abs{w}\le\beta$, with equality exactly when $s'=-s$. By Theorem~\ref{thm:sphere} the distance is at most $T_n(\abs{w})\le T_n(\beta)$ (it is $0$ if $w=0$). For $B=0$ and $s'=-s$ we have $c=0$, $\abs{w}=\beta$, and the distance is $T_n(\beta)$. If $\cB$ is compact, the distance is a continuous function on a compact set and the supremum is attained, at some $(B,s,s')$; if $\abs{w}<\beta$ there, the value is at most $T_n(\abs{w})<T_n(\beta)$; if $\abs{w}=\beta$, then $s'=-s$ and $c=\beta B\ne0$, and the inequality of Theorem~\ref{thm:sphere} is strict.
\end{proof}

\subsection{Lattice consequences}\label{sec:results-lattice}

The models and conventions are those of Section~\ref{sec:lattice}, where the following two corollaries are proved; $C_{ij}$ and $\alpha$ are defined in \eqref{eq:dob}.

\begin{corollary}[continuous-spin Ising models with an external field]\label{cor:ising}
Let the spins take values in $[-b,b]$, $0<b<\infty$, with single-spin density $\rho$ satisfying \textup{(S)} (for example, under the hypothesis of Theorem~\ref{thm:line}), and let the formal Hamiltonian be $-\sum_{i<j}J_{ij}s_is_j-\sum_ih_is_i$ with $\sup_i\sum_j\abs{J_{ij}}<\infty$. For $i\ne j$ put $S'_{ij}:=\sum_{k\ne i,j}\abs{J_{ik}}$. Then
\[
C_{ij}=W_{b\abs{J_{ij}}}(\lambda_{ij}),\qquad \lambda_{ij}:=\max\bigl(0,\ \abs{h_i}-b\,S'_{ij}\bigr),
\]
where $W_0:=0$. In particular $C_{ij}\le T_\rho(b\abs{J_{ij}})$. If $J_{ij}\ne0$, equality holds if and only if $\abs{h_i}\le b\,S'_{ij}$; if $J_{ij}=0$, then $C_{ij}=0=T_\rho(0)$ whatever the field. At zero field Dobrushin's condition is exactly $\sup_i\sum_jT_\rho(b\abs{J_{ij}})<1$, and it holds whenever $b\,\E_\rho\abs{t}\,\sup_i\sum_j\abs{J_{ij}}<1$; the constant is the limit of $T_\rho(a)/a$ as $a\to0$. For the uniform spin on $[-1,1]$, $T_\rho(a)=\tanh(a/2)$ and $\E_\rho\abs t=\frac12$: the condition is $\sup_i\sum_j\tanh(\abs{J_{ij}}/2)<1$, and it holds if $\sup_i\sum_j\abs{J_{ij}}<2$.
\end{corollary}

\begin{corollary}[$O(n)$ models and lattice gauge theories]\label{cor:models}
The following hold for the row sum $\alpha$ of \eqref{eq:dob}.
\begin{enumerate}
\item[(a)] \emph{$O(n)$ model on $\Z^d$}, $n\ge2$, $d\ge2$, weight $\exp(\beta\sum_{i\sim j}s_i\cdot s_j)$, $s_i\in S^{n-1}$: for every $\beta\ge0$ the row sum is $\alpha(\beta)=2d\,T_n(\beta)$. The criterion $\alpha<1$ holds if and only if $\beta<\beta_0(n,d)$, the root of $2d\,T_n=1$; $\beta_0(3,d)=\log\frac{2d+1}{2d-1}$.
\item[(b)] \emph{$U(1)$ lattice gauge theory on $\Z^d$}, $d\ge3$, weight $\exp(\beta\sum_p\cos\theta_p)$: for every $\beta\ge0$, $\alpha_d(\beta)=6(d-1)\,L_0(\beta)/I_0(\beta)$.
\item[(c)] \emph{$SU(2)$ lattice gauge theory on $\Z^d$}, $d\ge3$, weight $\exp(\frac\beta2\sum_p\tr U_p)$: for every $\beta\ge0$, $\alpha_d(\beta)=6(d-1)\,L_1(\beta)/I_1(\beta)$.
\end{enumerate}
In each case every nonzero coefficient equals $T_n(\beta)$ ($n=2$ in \textup{(b)}, $n=4$ in \textup{(c)}) and is attained when the two values of the changed neighbour give antipodal contributions and the remaining neighbours (staples) sum to zero. For $d=2$ in \textup{(b)} and \textup{(c)} the remaining staple cannot vanish and $\alpha_2(\beta)<6\,T_n(\beta)$ for every $\beta>0$. The statements for $n=2$, that is \textup{(b)} (including its case $d=2$) and the case $n=2$ of \textup{(a)}, are \CA{} through Theorem~\ref{thm:sphere}.
\end{corollary}

Certified enclosures of the thresholds are in Section~\ref{sec:thresholds}. Corollary~\ref{cor:ising} is post \post{mwu5ui2l-yv6akf} with the case $J_{ij}=0$ of the equality statement as in \post{mwuktusz-503bab}, which corrects \post{mwu5ulm1-yty5y7} (Theorem~H2 of \post{mwu5ui2l-yv6akf} already assumes $J_{ij}\ne0$); Corollary~\ref{cor:models} is post \post{mwsral57-a3b3lt}, where (b) and the case $n=2$ of (a) were stated for $\beta\le\frac12$; the extension to every $\beta$ is \post{mwueujgq-l42oe9}.

\section{Proof of Theorem~\ref{thm:line} and of Proposition~\ref{prop:moments}}\label{sec:line}

Throughout this section $\rho$ is as in the setting of Section~\ref{sec:results-line}. We first prove the monotonicity under condition~(S) at one point; this form is also used on the circle (Section~\ref{sec:circle}), where the density is unbounded at the ends of the interval.

\begin{proposition}\label{prop:core}
Let $a>0$, $\lambda>0$ with $\lambda+a<s^*$, and let
\begin{equation}\label{eq:tau}
\tau:=\frac{\psi(\lambda+a)-\psi(\lambda-a)}{2a}=\frac1{2a}\int_{\lambda-a}^{\lambda+a}m_s\,\dd s .
\end{equation}
Then $0<\tau<b$. If $\rho$ satisfies \textup{(S)} at $(\tau,\lambda)$, then $W_a'(\lambda)\le0$; if moreover $\Delta_{\tau,\lambda}<0$ on a set of positive measure, then $W_a'(\lambda)<0$.
\end{proposition}

\begin{proof}
\emph{Step 1 (the crossing point).} Put $s_\pm=\lambda\pm a$, $p=q_{s_+}$, $q=q_{s_-}$. Then $p(t)/q(t)=\e^{2at}Z(s_-)/Z(s_+)=\e^{2a(t-\tau)}$ on $(-b,b)$, with $\tau$ as in \eqref{eq:tau}. Since $\abs{m_s}<b$, we have $\abs{\tau}<b$; and $\tau>0$ because $m$ is odd and strictly increasing, so that its mean over an interval centred at $\lambda>0$ is positive. As $p>q$ exactly on $\{t>\tau\}$,
\begin{equation}\label{eq:WF}
W_a(\lambda)=F(s_+,\tau)-F(s_-,\tau),\qquad F(s,x):=q_s(t>x).
\end{equation}

\emph{Step 2 (the derivative).} For $\abs s<s^*$ and $x\in(-b,b)$ we have $\partial_sF(s,x)=\Cov_s(\one_{t>x},t)=:K(s,x)$ (differentiation under the integral sign, $\partial_sq_s=(t-m_s)q_s$) and $\partial_xF(s,x)=-q_s(x)$ (the density is continuous at $x$). Both partial derivatives are continuous on $(-s^*,s^*)\times(-b,b)$ ($\rho$ is continuous and $q_s$ has a first moment, locally uniformly in $s$), so $F$ is $C^1$ there; the crossing point $\tau=\tau(\lambda)$ is differentiable, and $p(\tau)=q(\tau)$, so the two terms containing $\tau'(\lambda)$ cancel in the derivative of \eqref{eq:WF}:
\begin{equation}\label{eq:Wprime}
W_a'(\lambda)=K(s_+,\tau)-K(s_-,\tau)=:K_+-K_- .
\end{equation}

\emph{Step 3 (four measures).} Write $u=t-\tau$. With $g(u):=C\rho(\tau+u)\e^{\lambda u}$, $C:=\e^{\lambda\tau}(Z(s_+)Z(s_-))^{-1/2}$, we have $p(\tau+u)=g(u)\e^{au}$ and $q(\tau+u)=g(u)\e^{-au}$ ($g$ is the geometric mean of the two densities). For $u>0$ put $g_+(u):=g(u)$, $g_-(u):=g(-u)$, and define four measures on $(0,\infty)$ by their densities
\[
\alpha:=g_+\e^{au},\qquad \beta:=g_-\e^{-au},\qquad \gamma:=g_-\e^{au},\qquad \delta:=g_+\e^{-au}:
\]
$\alpha$ is $p$ to the right of $\tau$, $\beta$ is $p$ to the left of $\tau$, reflected; $\gamma$ is $q$ to the left, reflected, and $\delta$ is $q$ to the right. For a measure $\mu$ on $(0,\infty)$ write $\abs{\mu}$ for its mass and $\overline{\mu}:=\int u\,\mu(\dd u)$ for its first moment. For any law of a real variable $u$ without an atom at $0$ and with a first moment, $\Cov(\one_{u>0},u)=P(u<0)\,\E[u;u>0]+P(u>0)\,\E[-u;u<0]$. Applied to $p$ and to $q$:
\[
K_+=\abs\beta \overline{\alpha}+\abs\alpha \overline{\beta},\qquad K_-=\abs\gamma \overline{\delta}+\abs\delta \overline{\gamma}.
\]

\emph{Step 4 (an identity).} Let $\Delta:=g_+-g_-$; it is $C$ times the function $\Delta_{\tau,\lambda}$ of \eqref{eq:Delta}. Since $\abs\alpha+\abs\beta=1=\abs\gamma+\abs\delta$,
\[
\begin{aligned}
&\varepsilon:=\abs\alpha-\abs\gamma=\abs\delta-\abs\beta,\qquad\text{that is,}\\
&\int_0^\infty\Delta(u)\sinh(au)\,\dd u=0\qquad\text{and}\qquad \varepsilon=\int_0^\infty\Delta(u)\cosh(au)\,\dd u .
\end{aligned}
\]
Put $x_1:=\overline{\alpha}-\overline{\gamma}=\int u\Delta\e^{au}\dd u$ and $x_2:=\overline{\delta}-\overline{\beta}=\int u\Delta\e^{-au}\dd u$. Substituting $\overline{\alpha}=\overline{\gamma}+x_1$, $\overline{\delta}=\overline{\beta}+x_2$, $\abs\alpha=\abs\gamma+\varepsilon$ and $\abs\delta=\abs\beta+\varepsilon$ in the two formulas of Step~3 gives
\begin{equation}\label{eq:identity}
K_+-K_-=\abs\beta\,x_1-\abs\gamma\,x_2+\varepsilon\,\bigl(\overline{\beta}-\overline{\gamma}\bigr).
\end{equation}

\emph{Step 5 (signs).} Let $\pi(\dd u):=\Delta(u)\sinh(au)\,\dd u$, a finite signed measure on $(0,\infty)$ of total mass $0$ (Step~4). By~(S) it is $\ge0$ on $(0,u_0)$ and $\le0$ on $(u_0,\infty)$. Hence for every nonincreasing $f$ on $(0,\infty)$ with $\int\abs f\,\dd\abs\pi<\infty$,
\begin{equation}\label{eq:signlemma}
\int f\,\dd\pi=\int\bigl(f-f(u_0)\bigr)\,\dd\pi\ \ge0
\end{equation}
(if $u_0\in\{0,\infty\}$, then $\pi$ has one sign and total mass $0$, so $\pi=0$). We apply \eqref{eq:signlemma} three times:
\begin{align*}
\varepsilon&=\int\coth(au)\,\dd\pi\ \ge0;\\
x_2&=\int\frac{2u}{\e^{2au}-1}\,\dd\pi\ \ge0,&&\text{the integrand is nonincreasing, as }1-x\le\e^{-x};\\
-x_1&=\int\frac{-2u}{1-\e^{-2au}}\,\dd\pi\ \ge0,&&\text{the integrand is nonincreasing, as }\e^{x}\ge1+x .
\end{align*}
The integrability condition holds: $\coth(au)\,\dd\abs\pi=\abs\Delta\cosh(au)\,\dd u$ is finite because $p$ and $q$ are integrable; the second integrand is bounded; and $2u(1-\e^{-2au})^{-1}\dd\abs\pi=u\abs\Delta\e^{au}\dd u$ is finite because $p$ and $q$ have first moments. Finally
\[
\overline{\beta}-\overline{\gamma}=-2\int_0^\infty u\,g_-(u)\sinh(au)\,\dd u<0 .
\]
So each of the three terms of \eqref{eq:identity} is $\le0$, and $W_a'(\lambda)\le0$ by \eqref{eq:Wprime}.

\emph{Strictness.} If $\Delta<0$ on a set of positive measure, then $\pi\ne0$, both its positive part on $(0,u_0)$ and its negative part on $(u_0,\infty)$ are nonzero, and since $\coth$ is strictly decreasing, \eqref{eq:signlemma} gives $\varepsilon>0$. Then the third term of \eqref{eq:identity} is negative.
\end{proof}

In words, Step~5 says that of the two tilts the one further from zero field is the more concentrated about the crossing point. The proof needs less than (S): \eqref{eq:signlemma} holds for the three functions above as soon as
\begin{equation}\label{eq:T}
\textup{(T)}\qquad \int_u^\infty\Delta_{\tau,\lambda}(v)\sinh(av)\,\dd v\le0\quad\text{for all }u>0 ,
\end{equation}
which is equivalent to $q_{\lambda+a}(\abs{t-\tau}<y)\ge q_{\lambda-a}(\abs{t-\tau}<y)$ for all $y>0$ (indeed $2C\int_u^\infty\Delta_{\tau,\lambda}\sinh(av)\,\dd v=p(\abs{t-\tau}>u)-q(\abs{t-\tau}>u)$); this is a comparison of the peakedness of the two laws about $\tau$, a notion with a literature that we have not read \cite{Birnbaum1948}. Condition (T) is used in this paper only for Remark~\ref{rem:routeB}, and the passage from (T) to \eqref{eq:signlemma} is written out in Online Resource~1 for the density concerned; (T) is sufficient but not necessary for $W_a'(\lambda)\le0$ (Section~\ref{sec:stop-T}).

\begin{lemma}\label{lem:S}
Under the hypothesis of Theorem~\ref{thm:line}, $s^*=\infty$ and $\rho$ satisfies \textup{(S)}. If $b<\infty$, then for all $\tau\in(0,b)$, $\lambda>0$ the function $\Delta_{\tau,\lambda}$ is negative on $(b-\tau,b+\tau)$; this last statement holds for every $\rho$ of the setting with $b<\infty$.
\end{lemma}

\begin{proof}
$V$ is even and $C^1$, so $V'$ is odd, continuous, and $V'(0)=0$. If $b=\infty$: a convex function on $[0,\infty)$ is either nonincreasing, or bounded below by $ct-C$ with some $c>0$; in the first case $V'\le0$ on $[0,\infty)$, $V$ is nonincreasing there and $\e^{-V}$ is not integrable. So $V'(t)\ge ct-C$, $V(t)\ge ct^2/2-Ct-C'$ for $t\ge0$, and $Z(s)<\infty$ for all $s$.

Fix $\tau\in(0,b)$ and $\lambda>0$. For $0<u<b-\tau$ both $\tau+u$ and $\tau-u$ lie in $(-b,b)$, and $\Delta_{\tau,\lambda}(u)$ has the sign of
\[
\begin{aligned}
&D(u):=2\lambda u-V(\tau+u)+V(\tau-u),\qquad D(0)=0,\\
&D'(u)=2\lambda-\bigl[V'(\tau+u)+V'(\tau-u)\bigr].
\end{aligned}
\]
For $0\le u\le\tau$ the bracket is the sum of the values of the convex function $V'$ at two points of $[0,b)$ symmetric about $\tau$, which is nondecreasing in $u$. For $u\ge\tau$ it equals $V'(u+\tau)-V'(u-\tau)$, because $V'$ is odd; this is the increment of a convex function over a window of fixed length $2\tau$ moving to the right, again nondecreasing in $u$. So $D'$ is nonincreasing and $D$ is concave on $[0,b-\tau)$ with $D(0)=0$: if $D(u)\le0$ at some $u$, then $D\le0$ on $[u,b-\tau)$. For $b-\tau\le u<b+\tau$ we have $\rho(\tau+u)=0<\rho(\tau-u)$ and $\Delta_{\tau,\lambda}(u)<0$; for $u\ge b+\tau$, $\Delta_{\tau,\lambda}(u)=0$. This is (S) with $u_0=\sup\{u<b-\tau:D(u)>0\}$ (and $u_0=0$ if the set is empty).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:line}]
By Lemma~\ref{lem:S} and Proposition~\ref{prop:core}, $W_a'(\lambda)\le0$ for every $\lambda>0$; $W_a$ is continuous, so it is nonincreasing on $[0,\infty)$, and it is even. If $b<\infty$, then $\Delta_{\tau,\lambda}<0$ on an interval and $W_a'(\lambda)<0$ for every $\lambda>0$.

Let $b=\infty$ and $W_a(\lambda)=W_a(0)$ for some $\lambda>0$ (the case $\lambda<0$ follows by evenness). Then $W_a$ is constant on $[0,\lambda]$; fix $\lambda'\in(0,\lambda)$, so that $W_a'(\lambda')=0$, and let $\tau>0$ be the crossing point at $\lambda'$. By Proposition~\ref{prop:core}, $\Delta_{\tau,\lambda'}\ge0$ almost everywhere, and since $\int\Delta_{\tau,\lambda'}\sinh(au)\,\dd u=0$, $\Delta_{\tau,\lambda'}=0$ almost everywhere, hence everywhere by continuity: $D(u)=2\lambda'u-V(\tau+u)+V(\tau-u)=0$ for all $u\ge0$. Differentiating, $V'(\tau+u)+V'(\tau-u)=2\lambda'$ for all real $u$ (the left side is even in $u$). As $V'$ is odd, $V'(t+2\tau)=2\lambda'-V'(-t)=V'(t)+2\lambda'$. So $G(t):=V'(t)-(\lambda'/\tau)t$ is convex on $[0,\infty)$ and periodic with period $2\tau$; a bounded convex function on a half-line is nonincreasing, so a periodic one is constant, and $G(0)=0$. Hence $V'(t)=(\lambda'/\tau)t$ and $\rho$ is a centred Gaussian density. Conversely the tilts of a centred Gaussian density are its translates, $q_{\lambda\pm a}$ are translates of $q_{\pm a}$ by the same vector, and $W_a$ is constant.
\end{proof}

\begin{remark}[the two-point measure]\label{rem:ising}
Theorem~\ref{thm:line} does not cover measures with atoms. For the Ising spin $\frac12(\delta_{-1}+\delta_1)$ a direct computation gives $W_a(\lambda)=\frac12\bigl(\tanh(\lambda+a)-\tanh(\lambda-a)\bigr)$, which is strictly decreasing in $\lambda>0$ (this is Remark~4 of \cite{Simon1979}); here $W_a$ is half the Wasserstein distance. For three atoms the conclusion fails (Section~\ref{sec:stop-ghs}). No statement for lattice systems should be read into Theorem~\ref{thm:line}: it is a statement about one spin.
\end{remark}

\subsection{Absolute central moments}\label{sec:moments}

\begin{lemma}\label{lem:momderiv}
Let $\varphi$ be as in Proposition~\ref{prop:moments}, $0<\lambda<s^*$, $m=m_\lambda$, $\sigma^2=\Var_\lambda(t)$, and $D_\lambda(u):=q_\lambda(m+u)-q_\lambda(m-u)$ for $u>0$. Then
\begin{equation}\label{eq:momderiv}
\frac{\dd}{\dd\lambda}\E_\lambda\varphi(\abs{t-m_\lambda})=\int_0^\infty\Bigl[\varphi(u)-\sigma^2\frac{\varphi'(u)}u\Bigr]\,u\,D_\lambda(u)\,\dd u .
\end{equation}
\end{lemma}

\begin{proof}
Since $\varphi'\ge0$ and $\varphi'(u)/u$ is nonincreasing, $\varphi'(u)\le\varphi'(1)u$ and $\varphi(u)\le\varphi(1)+\varphi'(1)u^2/2$ for $u\ge1$, so all integrals below converge for $\abs\lambda<s^*$; near $u=0$, $\varphi'$ is integrable and $q_\lambda$ is bounded near $m\in(-b,b)$. We have $\partial_\lambda q_\lambda=(t-m)q_\lambda$ and $\dd m_\lambda/\dd\lambda=\sigma^2$. For the dependence on the centre, let $\Gamma(c):=\int\varphi(\abs{t-c})q_\lambda(t)\,\dd t$; by Fubini's theorem $\Gamma(c)-\Gamma(c_0)=-\int_{c_0}^{c}\int\varphi'(\abs{t-c'})\sgn(t-c')\,q_\lambda(t)\,\dd t\,\dd c'$, and the inner integral is continuous in $c'$ near $m$, so $\Gamma'(m)=-\E_\lambda[\varphi'(\abs{t-m})\sgn(t-m)]$. Hence the derivative on the left of \eqref{eq:momderiv} is
$\E_\lambda[\varphi(\abs u)u]-\sigma^2\,\E_\lambda[\varphi'(\abs u)\sgn u]$ with $u=t-m$,
and folding the line at $m$ gives $\int_0^\infty\varphi(u)uD_\lambda\,\dd u-\sigma^2\int_0^\infty\varphi'(u)D_\lambda\,\dd u$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:moments}: the monotonicity]
Let $0<\lambda<s^*$. The function $D_\lambda$ is a positive multiple of $\Delta_{\tau,\lambda}$ at $\tau=m_\lambda\in(0,b)$: $D_\lambda(u)=\e^{\lambda m}Z(\lambda)^{-1}\Delta_{m,\lambda}(u)$. The signed measure $\pi_0(\dd u):=uD_\lambda(u)\,\dd u$ on $(0,\infty)$ has total mass $\E_\lambda(t-m)=0$, and by~(S) it is $\ge0$ on $(0,u_0)$ and $\le0$ on $(u_0,\infty)$. So for every nondecreasing $G$ on $(0,\infty)$ that is integrable for $\abs{\pi_0}$, $\int G\,\dd\pi_0=\int(G-G(u_0))\,\dd\pi_0\le0$ (if $u_0\in\{0,\infty\}$, then $\pi_0$ has one sign and mass $0$, so $\pi_0=0$; otherwise $G(u_0)$ is finite, which matters because $\varphi'(u)/u$ may tend to $\infty$ as $u\to0$). The function $G(u):=\varphi(u)-\sigma^2\varphi'(u)/u$ is nondecreasing, both terms being so, and it is integrable for $\abs{\pi_0}$: $\abs{G}\,u\abs{D_\lambda}\le(\varphi(u)u+\sigma^2\varphi'(u))(q_\lambda(m+u)+q_\lambda(m-u))$. By Lemma~\ref{lem:momderiv} the derivative of $\E_\lambda\varphi(\abs{t-m_\lambda})$ is $\le0$ for $0<\lambda<s^*$. The function is continuous and even in $\lambda$, which gives the bound by its value at $\lambda=0$. For $\varphi(u)=u^p$, $\varphi'(u)/u=pu^{p-2}$ is nonincreasing exactly for $p\le2$.
\end{proof}

For $p=2$, \eqref{eq:momderiv} reads $\frac{\dd}{\dd\lambda}\Var_\lambda(t)=\int u^3D_\lambda\,\dd u=\E_\lambda(t-m_\lambda)^3=\psi'''(\lambda)\le0$, the single-site GHS inequality, here for every density with~(S). For $p=1$ the monotonicity of the mean absolute deviation also follows from Theorem~\ref{thm:line}: by \eqref{eq:WF}, $W_a(\lambda)=\int_{\lambda-a}^{\lambda+a}K(s,\tau)\,\dd s$, and as $a\to0$, $\tau\to m_\lambda$ and $K(\lambda,m_\lambda)=\E_\lambda(t-m_\lambda)^+=\frac12\E_\lambda\abs{t-m_\lambda}$, so that
\begin{equation}\label{eq:smalla}
\lim_{a\to0}\frac{W_a(\lambda)}{a}=\E_\lambda\abs{t-m_\lambda}.
\end{equation}
For $p>2$ the function $G$ of the proof decreases on $(0,\sigma\sqrt{p-2})$, and the sign pattern of $D_\lambda$ alone no longer decides.

\begin{proof}[Proof of Proposition~\ref{prop:moments}: the counterexamples]
Let $\kappa_j(\lambda)$ be the cumulants of $q_\lambda$, so that $\kappa_j'=\kappa_{j+1}$, and let $K_j:=\kappa_j(0)$; the odd ones vanish. The central moments are $\mu_4=\kappa_4+3\kappa_2^2$ and $\mu_6=\kappa_6+15\kappa_4\kappa_2+10\kappa_3^2+15\kappa_2^3$. Differentiating twice and putting $\lambda=0$ gives $\mu_4'(0)=\mu_6'(0)=0$ and
\begin{align*}
\mu_4''(0)&=K_6+6K_2K_4=M_6-9M_2M_4+12M_2^3,\\
\mu_6''(0)&=K_8+15K_2K_6+35K_4^2+45K_2^2K_4 ,
\end{align*}
where $M_j=\E_\rho t^j$. For the uniform density on $[-1,1]$, $K_2=\frac13$, $K_4=-\frac2{15}$, $K_6=\frac{16}{63}$, $K_8=-\frac{16}{15}$, so $\mu_6''(0)=\frac{10}{63}>0$ (and $\mu_4''(0)=-\frac4{315}$). For $\rho\propto\e^{3t^2-t^4}$, for which $V'=4t^3-6t$ is convex on $t\ge0$, the moments $M_2,M_4,M_6$ are enclosed by rigorous quadrature in ball arithmetic and give $\mu_4''(0)\in(4.706,4.707)$ (certificate \cert{cert-N-moments.py}, line (e1); Online Resource~1). An example with $p=4$ that needs no computation, but is in the class~(S) only, is the arcsine density $\pi^{-1}(1-t^2)^{-1/2}$: for $(1-t^2)^\kappa$ with $N:=2\kappa+3$ one finds $\mu_4''(0)=12(8-3N)/(N^3(N+2)(N+4))$, which is $\frac18$ at $N=2$ (directly: $M_2=\frac12$, $M_4=\frac38$, $M_6=\frac5{16}$).
\end{proof}

We have no proof and no counterexample for $2<p\le3$ in the class of Theorem~\ref{thm:line} (a numerical search found no increase); for the Ising spin $\E\abs{t-m}^p=1+\frac{p(p-3)}2m^2+O(m^4)$, $m=\tanh\lambda$, so the zero-field maximum fails for every $p>3$ there.

\section{Spheres: proof of Theorem~\ref{thm:sphere} for $n\ge3$}\label{sec:sphere}

\subsection{Reduction to one dimension}\label{sec:reduction}

Let $n\ge2$, $c,w\in\R^n$, $w\ne0$, and put $a=\abs w$, $e=w/a$, $\lambda=c\cdot e$, $r=\abs{c-\lambda e}$. The reflection $x\mapsto x-2(e\cdot x)e$ exchanges $p_{c+w}$ and $p_{c-w}$ after $\lambda\mapsto-\lambda$, so we may assume $\lambda\ge0$. The density ratio of $p_{c+w}$ and $p_{c-w}$ is a constant times $\e^{2at}$, $t:=e\cdot x$; it is a function of $t$, so the total-variation distance of the two laws equals that of the laws of $t$ under them. Under $\sigma$, $t$ has density proportional to $(1-t^2)^{\kappa}$ on $(-1,1)$, $\kappa:=(n-3)/2$, and given $t$ the component of $x$ orthogonal to $e$ is uniform on a sphere $S^{n-2}$ of radius $y:=\sqrt{1-t^2}$. The average of $\e^{h\cdot\omega}$ over the unit sphere $S^{m-1}$ is $\sum_k(\abs h^2/4)^k/(k!\,(m/2)_k)$, where $(x)_k=x(x+1)\cdots(x+k-1)$, because $\E\,\omega_1^{2k}=(\frac12)_k/(\frac m2)_k$ and $(2k)!=4^kk!(\frac12)_k$. Therefore the average of $\e^{c\cdot x}$ given $t$ is $\e^{\lambda t}\Phi(ry)$ with
\begin{equation}\label{eq:Phi}
\Phi(z):=F_{(n-1)/2}\bigl(z^2/4\bigr),\qquad F_{\mathsf b}(x):=\sum_{k\ge0}\frac{x^k}{k!\,(\mathsf b)_k}\quad(\mathsf b>0)
\end{equation}
($\Phi=\cosh$ for $n=2$, where $S^0$ consists of two points; $\Phi(z)=I_0(z)$ for $n=3$; $\Phi(z)=\sinh z/z$ for $n=4$). So under $p_{c\pm w}$ the variable $t$ has the laws $q_{\lambda\pm a}$ of Section~\ref{sec:results-line} for the even density on $(-1,1)$ proportional to
\begin{equation}\label{eq:rhor}
\rho_r(t):=(1-t^2)^{\kappa}\,\Phi\bigl(r\sqrt{1-t^2}\bigr),
\end{equation}
and
\[
\tv{p_{c+w}-p_{c-w}}=W(\lambda,r):=W_a(\lambda)\ \text{for the density }\rho_r .
\]
For $r=0$ and $\lambda=0$ this is \eqref{eq:Tn}. Moreover $T_n$ is strictly increasing: for $\rho_0$, $T_n(a)=q_a(t>0)-q_{-a}(t>0)=2q_a(t>0)-1$ has derivative $2\Cov_a(\one_{t>0},t)>0$; the same computation shows that $T_\rho$ is strictly increasing for every $\rho$ of Section~\ref{sec:results-line}.

\subsection{The transverse step}\label{sec:transverse}

\begin{lemma}\label{lem:transverse}
For every $n\ge2$, $a>0$ and $r>0$: $W(0,r)<W(0,0)=T_n(a)$.
\end{lemma}

\begin{proof}
At $\lambda=0$ the crossing point is $0$, and by \eqref{eq:W}, $W(0,r)=\E_r\sinh(a\abs t)/\E_r\cosh(at)$, where $\E_r$ is the expectation for the density proportional to $\rho_r$. Let $\gamma(t):=\sinh(a\abs t)-T_n(a)\cosh(at)$. Then $\E_0\gamma=0$, and $\gamma$ is strictly increasing in $\abs t$, its derivative with respect to $\abs t$ being $a(\cosh(at)-T_n(a)\sinh(a\abs t))>0$ because $T_n(a)<1$. The function $\Phi(r\sqrt{1-t^2})$ is strictly decreasing in $\abs t$, as $\Phi$ is increasing on $[0,\infty)$. For an increasing and a decreasing function of the same variable $\abs t$ the covariance is negative (Chebyshev's inequality: $\E[(f(X)-f(X'))(g(X)-g(X'))]<0$ for independent copies $X,X'$), so $\E_0[\Phi(r\sqrt{1-t^2})\,\gamma(t)]<\E_0[\Phi(r\sqrt{1-t^2})]\,\E_0[\gamma]=0$, that is $\E_r\gamma<0$.
\end{proof}

\subsection{The longitudinal step}\label{sec:longitudinal}

For $n\ge3$ we show that $\rho_r$ satisfies the hypothesis of Theorem~\ref{thm:line}. This needs three sign properties of the logarithmic derivative of $F_{\mathsf b}$, which we prove from the differential equation of $F_{\mathsf b}$ alone. (In \post{mwsrakw7-r0z87e} they were taken from the product of $\Phi$ over the zeros of a Bessel function; the argument below, from \post{mwu5uha2-kg9kv5}, uses no property of the zeros.)

\begin{lemma}\label{lem:riccati}
Let $\mathsf b>0$, $F=F_{\mathsf b}$ as in \eqref{eq:Phi}, and $u:=F'/F$ on $[0,\infty)$. Then $F\ge1$, $F'>0$, and for $x>0$:
\begin{align}
x^{\mathsf b}F(x)^2\,(xu)'(x)&=\int_0^xs^{\mathsf b-1}F(s)^2\,\dd s>0,\label{eq:I1}\\
x^{\mathsf b+1}F(x)^2\,u'(x)&=-\int_0^xs^{\mathsf b}F'(s)^2\,\dd s<0,\label{eq:I2}\\
x^{\mathsf b+2}F(x)^2\,u''(x)&=\int_0^x2s^{\mathsf b+1}F(s)^2\,\bigl(-u'(s)\bigr)\bigl(u(s)+(su)'(s)\bigr)\,\dd s>0.\label{eq:I3}
\end{align}
So $u>0$, $u'<0$, $u''>0$ on $(0,\infty)$, and $xu$ is increasing.
\end{lemma}

\begin{proof}
The series has infinite radius of convergence and positive coefficients $a_k=1/(k!(\mathsf b)_k)$, so $F\ge1$ and $F'>0$ on $[0,\infty)$. The coefficient of $x^k$ in $xF''+\mathsf bF'$ is $(k+1)(k+\mathsf b)a_{k+1}=a_k$; hence
\begin{equation}\label{eq:ode}
xF''+\mathsf bF'=F .
\end{equation}
Since $u'=F''/F-u^2$, \eqref{eq:ode} gives the Riccati equation $xu'=1-\mathsf bu-xu^2$. Each of \eqref{eq:I1}--\eqref{eq:I3} states that a function vanishing at $0$ has a given derivative; the integrands are continuous on $(0,x]$ and integrable at $0$ because $\mathsf b>0$, and the three functions on the left tend to $0$ as $x\to0$ because $u$, $u'$, $u''$ are bounded near $0$.

\eqref{eq:I1}. Put $p:=xu$. The Riccati equation gives $xp'=p+x-\mathsf bp-p^2$, and differentiating, $xp''+(\mathsf b+2p)p'=1$. Since $(x^{\mathsf b}F^2)'=x^{\mathsf b-1}F^2(\mathsf b+2p)$,
\[
(x^{\mathsf b}F^2p')'=x^{\mathsf b-1}F^2\bigl[xp''+(\mathsf b+2p)p'\bigr]=x^{\mathsf b-1}F^2 .
\]

\eqref{eq:I2}. Put $v:=u'$. Differentiating $xv=1-\mathsf bu-xu^2$ gives $xv'+(\mathsf b+1+2xu)v=-u^2$. Hence
\[
(x^{\mathsf b+1}F^2v)'=x^{\mathsf b}F^2\bigl[xv'+(\mathsf b+1+2xu)v\bigr]=-x^{\mathsf b}F^2u^2=-x^{\mathsf b}F'^2 .
\]

\eqref{eq:I3}. Differentiating once more, $xv''+(\mathsf b+2+2xu)v'=-2v(2u+xv)$, so
\[
(x^{\mathsf b+2}F^2v')'=x^{\mathsf b+1}F^2\bigl[xv''+(\mathsf b+2+2xu)v'\bigr]=-2x^{\mathsf b+1}F^2\,v\,(2u+xv),
\]
and $2u+xv=u+(u+xu')=u+p'$. By \eqref{eq:I2} $v<0$, by \eqref{eq:I1} $p'>0$, and $u>0$: the right side is positive.
\end{proof}

\begin{lemma}\label{lem:convex}
Let $n\ge3$ and $r\ge0$. Then $V:=-\log\rho_r$ is even and smooth on $(-1,1)$, and $V'$ is convex on $[0,1)$.
\end{lemma}

\begin{proof}
Write $V(t)=-\kappa\log(1-t^2)-H(1-t^2)$ with $H(Y):=\log\Phi(r\sqrt Y)=\log F_{\mathsf b}(r^2Y/4)$, $\mathsf b=(n-1)/2$. By Lemma~\ref{lem:riccati}, with $x=r^2Y/4$,
\[
H'(Y)=\tfrac{r^2}4u(x)\ge0,\qquad H''(Y)=\bigl(\tfrac{r^2}4\bigr)^2u'(x)\le0,\qquad H'''(Y)=\bigl(\tfrac{r^2}4\bigr)^3u''(x)\ge0
\]
for $Y\in[0,1]$. Differentiating twice, with $Y=1-t^2$,
\[
V''(t)=\frac{2\kappa(1+t^2)}{(1-t^2)^2}+2H'(Y)-4t^2H''(Y).
\]
Each of the three terms is nondecreasing in $t\in[0,1)$: the first because $\kappa\ge0$; the second because $H'$ is nonincreasing in $Y$ and $Y$ decreases in $t$; the third because $-H''\ge0$ is nonincreasing in $Y$ (as $H'''\ge0$) and $t^2$ increases. So $V''$ is nondecreasing and $V'$ is convex on $[0,1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere} for $n\ge3$]
By Lemma~\ref{lem:convex} and Theorem~\ref{thm:line} with $b=1$, $W(\lambda,r)$ is strictly decreasing in $\lambda\ge0$ for each $r\ge0$ and $a>0$. With Lemma~\ref{lem:transverse}, $W(\lambda,r)\le W(0,r)\le W(0,0)=T_n(a)$, and equality in both steps requires $\lambda=0$ and $r=0$, that is $c=0$. The statement on $T_n$ was proved in Section~\ref{sec:reduction}; applying the inequality to $c=(h+k)/2$, $w=(h-k)/2$ gives $\tv{p_h-p_k}\le T_n(\abs{h-k}/2)$.
\end{proof}

For $n=2$ we have $\kappa=-\frac12$: the factor $(1-t^2)^{-1/2}$ of \eqref{eq:rhor} is increasing in $\abs t$, the first term of $V''$ is decreasing, and $V'$ is not convex. Lemmas~\ref{lem:transverse} and~\ref{lem:riccati} still hold for $n=2$ and are used in the next section.

Two consequences of Proposition~\ref{prop:moments} on spheres may be recorded here. Let $e$ be a unit vector, $t=e\cdot x$, $n\ge3$, and $\varphi$ as in Proposition~\ref{prop:moments}. Then for every $c\in\R^n$, $\E_{p_c}\varphi(\abs{t-\E_{p_c}t})\le\E_\sigma\varphi(\abs t)$: by Lemma~\ref{lem:convex} and Proposition~\ref{prop:moments} the left side is at most $\E_{\rho_r}\varphi(\abs t)$ with $r$ the length of the part of $c$ orthogonal to $e$, and this is at most $\E_{\rho_0}\varphi(\abs t)$ by the argument of Lemma~\ref{lem:transverse} ($\varphi(\abs t)$ is nondecreasing in $\abs t$). In particular the mean absolute deviation of every linear projection is at most $c_n:=\E_\sigma\abs t=\Gamma(\frac n2)/(\sqrt\pi\,\Gamma(\frac{n+1}2))$, and, writing $\Cov(f,t)=\E[(f-k)(t-\E t)]$ with $k$ the midpoint of the range of $f$,
\begin{equation}\label{eq:covbound}
\abs{\Cov_{p_c}(f(x),e\cdot x)}\le\tfrac12\bigl(\sup f-\inf f\bigr)\,c_n
\end{equation}
for every bounded measurable $f$ on the sphere, with equality at $c=0$, $f=\sgn(e\cdot x)$. This is a counterpart for bounded functions of the covariance lemma of \cite{LeakeLi2026} for Lipschitz functions. For $n=4$, $c_4=\frac4{3\pi}$, and the mean absolute deviation above is the quantity $M(\kappa,q)$ of \cite[Section~3.2]{Cohen2026} with $\kappa=\abs c$ and $q=e$; the bound $M(\kappa,q)\le\frac4{3\pi}$, proved there for $\kappa\le805/1024$ \cite[Theorem~4.2]{Cohen2026}, therefore holds for every $\kappa\ge0$.

\section{The circle: proof of Theorem~\ref{thm:sphere} for $n=2$}\label{sec:circle}

Throughout this section $n=2$. By Section~\ref{sec:reduction} we take $w=(a,0)$, $a>0$, and $c=(\lambda,r)$ with $\lambda\ge0$, $r\ge0$ (the reflection $x_2\mapsto-x_2$ fixes the distance), and
\[
\begin{aligned}
&W(\lambda,r)=\tv{p_{c+w}-p_{c-w}}=\tv{q_{\lambda+a}-q_{\lambda-a}},\\
&q_s\propto\e^{st}\rho_r(t),\qquad \rho_r(t)=\frac{\cosh(ry)}{y},\qquad y=\sqrt{1-t^2}.
\end{aligned}
\]
The density $\rho_r$ is continuous and positive on $(-1,1)$ and integrable, so it is a density of the setting of Section~\ref{sec:results-line} with $b=1$, and Proposition~\ref{prop:core} applies to it. We must show $W(\lambda,r)\le T_2(a)=L_0(a)/I_0(a)$, with equality only for $\lambda=r=0$. For $r\le4$ this is done by hand through condition~(S) (Section~\ref{sec:circle-small}); for $r\ge4$ by a direct lower bound for the overlap of the two laws, which is compared with $1-T_2(a)$ by hand on the unbounded part of the parameter space and by interval arithmetic on a compact part (Section~\ref{sec:circle-large}).

\begin{lemma}\label{lem:A}
Let $A:=I_1/I_0$. Then \textup{(a)} $0<A(R)<1$ for $R>0$; \textup{(b)} $A(R)/R$ is strictly decreasing and $RA(R)$ is increasing on $(0,\infty)$; \textup{(c)} under $p_{(s,r)}$ the coordinate $x_1$ has mean $m_s=sA(R)/R$ and variance at most $A(R)/R$, where $R=\sqrt{s^2+r^2}$.
\end{lemma}

\begin{proof}
For $n=2$, $\int\e^{h\cdot x}\sigma(\dd x)=I_0(\abs h)=F_1(\abs h^2/4)$ in the notation \eqref{eq:Phi}. With $u=F_1'/F_1$ and $x=R^2/4$ we get $A(R)=(\log I_0)'(R)=\frac R2u(x)$, so $A(R)/R=\frac12u(R^2/4)$ and $RA(R)=2xu(x)$, and (b) is Lemma~\ref{lem:riccati}, \eqref{eq:I2} and \eqref{eq:I1}, with $\mathsf b=1$. Let $\vartheta$ be the angle of $x$ measured from the direction of $h$, $\abs h=R$. Then $A(R)=\E\cos\vartheta\in(0,1)$, which is (a), and the mean of $x$ is $A(R)h/R$. Further $\Var(\cos\vartheta)=A'(R)$ (the second derivative of $\log I_0$), $\E\sin^2\vartheta=A(R)/R$ (integrate $\sin\vartheta\cdot\sin\vartheta\,\e^{R\cos\vartheta}$ by parts), and $\Cov(\cos\vartheta,\sin\vartheta)=0$ by symmetry. If the direction of $h=(s,r)$ makes the angle $\omega$ with the first axis, $x_1=\cos\omega\cos\vartheta-\sin\omega\sin\vartheta$ and $\Var(x_1)=\cos^2\omega\,A'(R)+\sin^2\omega\,A(R)/R\le A(R)/R$, because $A'\le A/R$ by (b).
\end{proof}

\subsection{Transverse field $r\le4$}\label{sec:circle-small}

\begin{lemma}\label{lem:small-r}
Let $0\le r\le4$, $a>0$, $\lambda>0$, and let $\tau\in(0,1)$ be the crossing point \eqref{eq:tau} for $\rho_r$. Then $\Delta_{\tau,\lambda}>0$ on $(0,1-\tau)$ and $\Delta_{\tau,\lambda}<0$ on $(1-\tau,1+\tau)$. Consequently $W(\lambda,r)$ is strictly decreasing in $\lambda\ge0$.
\end{lemma}

\begin{proof}
\emph{A bound for the logarithmic derivative.} Let $\ell:=\log\rho_r=\log\cosh(ry)-\log y$. Since $y'=-t/y$,
\[
\ell'(t)=\frac t{y^2}-\frac{rt\tanh(ry)}{y}=-t\,r^2\,g(ry),\qquad g(z):=\frac{z\tanh z-1}{z^2}
\]
(for $r=0$ read $\ell'(t)=t/y^2$). For $z>0$ we have $\tanh z<1$ and $4(z-1)\le z^2$, hence
\[
g(z)<\frac{z-1}{z^2}\le\frac14 .
\]
So $\ell'(t)\ge-\frac14r^2t$ for $0\le t<1$, and $\ell'$ is odd.

\emph{A bound for the log-ratio.} For $0<u<1-\tau$, $\Delta_{\tau,\lambda}(u)$ has the sign of $D(u):=2\lambda u+\ell(\tau+u)-\ell(\tau-u)=2\lambda u+\int_{\tau-u}^{\tau+u}\ell'(t)\,\dd t$. If $u\le\tau$, the range of integration lies in $[0,1)$ and the integral is at least $-\frac14r^2\int_{\tau-u}^{\tau+u}t\,\dd t=-\frac12r^2\tau u$. If $u>\tau$, the part of the integral over $[-(u-\tau),u-\tau]$ vanishes because $\ell'$ is odd, and the rest, over $[u-\tau,u+\tau]\subset[0,1)$, is again at least $-\frac12r^2\tau u$. So
\begin{equation}\label{eq:Dbound}
D(u)\ge2u\bigl(\lambda-\tfrac14r^2\tau\bigr)\qquad(0<u<1-\tau).
\end{equation}

\emph{A bound for the crossing point.} By Lemma~\ref{lem:A}(c), $m_s=s\,\phi(s)$ with $\phi(s):=A(R)/R$, $R=\sqrt{s^2+r^2}$; $\phi$ is even and, by Lemma~\ref{lem:A}(b), nonincreasing in $\abs s$. Recall that $\tau$ is the mean of $m$ over $[\lambda-a,\lambda+a]$. If $\lambda\ge a$, then $\phi\le\phi(\lambda-a)$ on that interval and $\tau\le\phi(\lambda-a)\frac1{2a}\int_{\lambda-a}^{\lambda+a}s\,\dd s=\lambda\,\phi(\lambda-a)$. If $\lambda<a$, the part over $[\lambda-a,a-\lambda]$ cancels because $m$ is odd, and $\tau=\frac1{2a}\int_{a-\lambda}^{a+\lambda}s\,\phi(s)\,\dd s\le\lambda\,\phi(a-\lambda)$. In both cases, with $\kappa_-:=\abs{c-w}=\sqrt{r^2+(\lambda-a)^2}\ge r$ and Lemma~\ref{lem:A}(a),(b),
\begin{equation}\label{eq:taubound}
\tau\le\lambda\,\frac{A(\kappa_-)}{\kappa_-}\le\lambda\,\frac{A(r)}{r}<\frac\lambda r
\end{equation}
(for $r=0$ the middle term is read as its limit $\frac12$ and the last inequality is not needed).

\emph{Conclusion.} By \eqref{eq:Dbound} and \eqref{eq:taubound}, $D(u)\ge2u\lambda(1-\frac14rA(r))>0$ on $(0,1-\tau)$ when $r\le4$. On $(1-\tau,1+\tau)$, $\rho_r(\tau+u)=0<\rho_r(\tau-u)$, so $\Delta_{\tau,\lambda}<0$ there, and $\Delta_{\tau,\lambda}=0$ beyond. This is~(S) at $(\tau,\lambda)$ with $u_0=1-\tau$, and Proposition~\ref{prop:core} gives $W_a'(\lambda)<0$.
\end{proof}

The elementary bound $g<\frac14$ is what limits this argument to $r\le4$. In \post{mwu5uhjz-qbvnt3} the same argument is carried out with the certified constant $\sup g<0.23717$ and reaches $r\le\frac{19}4$; the simplification to $g<\frac14$, which makes the case $r\le4$ independent of any computation, was pointed out in a check of the posts by GPT-6 models (\post{mwuqp82l-ok58lv}, which replaced an earlier version \post{mwujs7a1-xcbmcp}; see Section~\ref{sec:how}).

\subsection{Transverse field $r\ge4$: a lower bound for the overlap}\label{sec:circle-large}

In this subsection $r>0$. Let $\kappa_\pm:=\abs{c\pm w}=\sqrt{(\lambda\pm a)^2+r^2}$, and let
\[
\begin{aligned}
&O:=\int\min(p_{c+w},p_{c-w})=1-W(\lambda,r),\\
&O_0(a):=1-T_2(a)=\frac{N(a)}{I_0(a)},\qquad N(a):=\E_\sigma\e^{-a\abs{x_1}} ,
\end{aligned}
\]
the last by \eqref{eq:Tn}, since $\cosh(ax_1)-\sinh(a\abs{x_1})=\e^{-a\abs{x_1}}$ and $\E_\sigma\cosh(ax_1)=I_0(a)$. The claim $W<T_2(a)$ is $O>O_0(a)$. The letters $S,B,k,k',\delta$ introduced next have these meanings only in this subsection and in Appendix~\ref{app:boxes} (elsewhere $B$ is a background field, $\delta$ one of the four measures of Proposition~\ref{prop:core}, and $k$ an index).

\begin{lemma}[confocal coordinates]\label{lem:confocal}
Put $S:=\frac12(\kappa_++\kappa_-)$, $B:=\sqrt{S^2-a^2}$, $\delta:=S-B=a^2/(S+B)$, $k:=\lambda/S$, $k':=\sqrt{1-k^2}$, $\theta_0:=\arccos k$ and $x_0:=(k,k')$. Then $S>a$, $0\le k<1$, $0<\delta<a$, $\theta_0\in(0,\frac\pi2]$, and
\[
\kappa_\pm=S\pm ak,\qquad r=Bk'\ \ (\text{so }B\ge r),\qquad S-c\cdot x_0=\delta k'^2,
\]
\[
g_+:=(\lambda+a)k'-rk=k'(a+\delta k),\qquad g_-:=rk-(\lambda-a)k'=k'(a-\delta k)>0 .
\]
\end{lemma}

\begin{proof}
$S>a$ by the triangle inequality for $c+w$ and $w-c$, strictly because $r>0$; $S\ge\abs c>\lambda$ likewise, so $k<1$. From $\kappa_+^2-\kappa_-^2=4a\lambda$ we get $\kappa_+-\kappa_-=2a\lambda/S$, hence $\kappa_\pm=S\pm ak$. Inserting $\kappa_+=S+ak$ and $\lambda=Sk$ in $\kappa_+^2=(\lambda+a)^2+r^2$ gives $r^2=(S^2-a^2)(1-k^2)$. Then $c\cdot x_0=Sk^2+Bk'^2$, so $S-c\cdot x_0=(S-B)k'^2$; and $(\lambda+a)k'-rk=k'(Sk+a-Bk)$, $rk-(\lambda-a)k'=k'(Bk-Sk+a)$. Finally $\delta=a^2/(S+B)<a$ because $S>a$. (The origin lies on the ellipse with foci $c\pm w$ and semi-axes $S$, $B$.)
\end{proof}

\begin{proposition}[overlap bound]\label{prop:D}
For all $\lambda\ge0$, $r>0$, $a>0$,
\[
O\ \ge\ \Low:=\Cn(\kappa_-)\,\e^{-\delta k'^2}\Bigl[M(g_+,\kappa_+;2\pi-2\theta_0)+M(g_-,\kappa_-;2\theta_0)\Bigr],
\]
where $\Cn(t):=\e^t/(2\pi I_0(t))$ and $M(g,t;U):=\int_0^U\exp(-gu-\tfrac12tu^2)\,\dd u$.
\end{proposition}

\begin{proof}
Write points of the circle as $x=(\cos\theta,\sin\theta)$; the density of $p_h$ in $\theta$ is $\e^{h\cdot x}/(2\pi I_0(\abs h))$.

(1) By Lemma~\ref{lem:confocal}, $p_{c\pm w}(x)=\Cn(\kappa_\pm)\exp(c\cdot x\pm ax_1-\kappa_\pm)=\Cn(\kappa_\pm)\exp\bigl(c\cdot x-S\pm a(x_1-k)\bigr)$. The function $\Cn$ is increasing, since $(\log\Cn)'=1-A>0$, and $\kappa_-\le\kappa_+$. Hence at every point
\[
\min(p_{c+w},p_{c-w})\ge\Cn(\kappa_-)\exp\bigl(c\cdot x-S-a\abs{x_1-k}\bigr).
\]

(2) For real $\vartheta$ and $u$, $\cos(\vartheta+u)\ge\cos\vartheta-u\sin\vartheta-\frac12u^2$ (Taylor's formula; $\abs{\cos''}\le1$).

(3) On the arc $\theta=\theta_0+u$, $0<u<2\pi-2\theta_0$, we have $x_1\le k$, so $c\cdot x-a\abs{x_1-k}=(c+w)\cdot x-ak=\kappa_+\cos(\theta-\omega_+)-ak$, where $\omega_\pm$ is the direction of $c\pm w$. By (2) with $\vartheta=\theta_0-\omega_+$, and because $\kappa_+\sin(\theta_0-\omega_+)=(\lambda+a)k'-rk=g_+$ and $w\cdot x_0=ak$, this is at least $(c+w)\cdot x_0-ak-g_+u-\frac12\kappa_+u^2=c\cdot x_0-g_+u-\frac12\kappa_+u^2$.

(4) On the arc $\theta=\theta_0-u$, $0<u<2\theta_0$, we have $x_1\ge k$, and in the same way, with $\kappa_-\sin(\theta_0-\omega_-)=(\lambda-a)k'-rk=-g_-$, $c\cdot x-a\abs{x_1-k}=(c-w)\cdot x+ak\ge c\cdot x_0-g_-u-\frac12\kappa_-u^2$.

(5) The two arcs are disjoint. Integrating the bound of (1) over them, with (3), (4) and $S-c\cdot x_0=\delta k'^2$, gives the claim.
\end{proof}

No property of the true crossing point of the two densities is used: $k$ is where the two exponents cross once both normalising constants are replaced by the smaller one. The next three lemmas make $\Low$ and $O_0$ explicit.

\begin{lemma}\label{lem:e1}
For $t>0$, $I_0(t)\,\e^{-t}\sqrt{2\pi t}\le e_1(t):=1+\dfrac{0.2072}{t}+\tfrac12\e^{-t}\sqrt{2\pi t}$. The function $e_1$ is decreasing on $[\frac12,\infty)$; hence $\Cn(t)\ge\sqrt{t/(2\pi)}/e_1(t)$, and this lower bound is increasing on $[\frac12,\infty)$.
\end{lemma}

\begin{proof}
With $v=1-\cos\theta$, $I_0(t)\e^{-t}=\frac1\pi\int_0^\pi\e^{-t(1-\cos\theta)}\dd\theta=\frac1\pi\int_0^2\e^{-tv}(v(2-v))^{-1/2}\dd v$. On $[0,1]$, $(1-v/2)^{-1/2}\le1+(\sqrt2-1)v$ by convexity, so that part is at most $\frac1\pi\int_0^\infty\e^{-tv}(2v)^{-1/2}(1+(\sqrt2-1)v)\,\dd v=(2\pi t)^{-1/2}\bigl(1+(\sqrt2-1)/(2t)\bigr)$, and $(\sqrt2-1)/2<0.2072$. On $[1,2]$, $\e^{-tv}\le\e^{-t}$ and $\int_1^2(v(2-v))^{-1/2}\dd v=\frac\pi2$. Both $1/t$ and $\e^{-t}\sqrt t$ decrease on $[\frac12,\infty)$.
\end{proof}

\begin{lemma}\label{lem:M}
For $g\ge0$, $t>0$ and $0<U\le\infty$: $M(g,t;\infty)\ge1/(g+\sqrt t)$ and $M(g,t;U)\ge(1-\e^{-tU^2/2})\,M(g,t;\infty)$.
\end{lemma}

\begin{proof}
Let $\mathcal R(x):=\int_0^\infty\e^{-xu-u^2/2}\dd u$; then $\mathcal R'=x\mathcal R-1$. For $f:=\mathcal R-1/(1+x)$ we find $(f\e^{-x^2/2})'=-x\e^{-x^2/2}/(1+x)^2\le0$ on $x\ge0$, and $f\e^{-x^2/2}\to0$ as $x\to\infty$, so $f\ge0$. Now $M(g,t;\infty)=\mathcal R(g/\sqrt t)/\sqrt t$. For the second claim put $u=U+v$ in the tail: $\int_U^\infty\e^{-gu-tu^2/2}\dd u\le\e^{-tU^2/2}M(g,t;\infty)$.
\end{proof}

\begin{lemma}\label{lem:O0}
$N(a)\le1/a$ and $I_0(a)\ge\e^a\erf(\pi\sqrt{a/2})/\sqrt{2\pi a}$, so
\[
O_0(a)\le\sqrt{2\pi/a}\;\e^{-a}\big/\erf\bigl(\pi\sqrt{a/2}\bigr).
\]
Moreover $O_0$ is decreasing, and $L_0(a)=\frac2\pi\sum_{j\ge0}a^{2j+1}/((2j+1)!!)^2$.
\end{lemma}

\begin{proof}
$N(a)=\frac2\pi\int_0^{\pi/2}\e^{-a\sin\phi}\dd\phi\le\frac2\pi\int_0^{\pi/2}\e^{-2a\phi/\pi}\dd\phi\le\frac1a$, and $I_0(a)=\frac1\pi\int_0^\pi\e^{a\cos\theta}\dd\theta\ge\frac{\e^a}\pi\int_0^\pi\e^{-a\theta^2/2}\dd\theta$. $N$ decreases and $I_0$ increases. The series for $L_0=I_0T_2=\E_\sigma\sinh(a\abs{x_1})$ follows from $\E_\sigma\abs{x_1}^{2j+1}=\frac2\pi\frac{(2j)!!}{(2j+1)!!}$ (Wallis) and $(2j+1)!=(2j+1)!!\,(2j)!!$.
\end{proof}

\begin{proposition}\label{prop:E}
If $r\ge4$, then $W(\lambda,r)<T_2(a)$ for every $a>0$ and every $\lambda\ge0$. The proof is \CA{} in four places, marked \textup{[C]}: the comparisons in Step~0 (one comparison of constants, and 88 cells on $\frac12\le a\le\frac85$), two comparisons of constants in Step~1, the comparison in Step~2 (1,434 cells), and Step~3 (194 boxes). All are decided by certificate \cert{cert-circleD2.py} in ball arithmetic at exact rational points and again, with independent arithmetic, by \cert{cert-circleD2b.py}.
\end{proposition}

\begin{proof}
\emph{Step 0: $0<a\le\frac85$.} By \eqref{eq:WF}, $W=\int_{\lambda-a}^{\lambda+a}K(s,\tau)\,\dd s$ with $\tau$ fixed, and $K(s,\tau)=\E_s[(\one_{t>\tau}-\frac12)(t-m_s)]\le\frac12\sqrt{\Var_s(t)}$. By Lemma~\ref{lem:A}(b),(c), $\Var_s(t)\le A(R)/R\le A(r)/r\le A(4)/4$. So $W\le a\sqrt{A(4)/4}$. For $a\le\frac12$ we have $T_2(a)\ge2a/(\pi I_0(\frac12))$, by the first term of the series of Lemma~\ref{lem:O0} and $I_0(a)\le I_0(\frac12)$, and $\sqrt{A(4)/4}<2/(\pi I_0(\frac12))$ \textup{[C]} ($0.4647<0.5985$). For $\frac12\le a\le\frac85$: with $a_i=\frac12+\frac i{80}$, $T_2(a_i)>a_{i+1}\sqrt{A(4)/4}$ for $i=0,\dots,87$ \textup{[C]}, and $T_2$ is increasing.

From now on $a\ge\frac85$. By Proposition~\ref{prop:D} it is enough to show $\Low>O_0(a)$. Here $\kappa_\pm\ge r\ge4$, $B\ge r\ge4$ and $2\pi-2\theta_0\ge\pi$. Dropping the second $M$ and using Lemmas~\ref{lem:e1} and~\ref{lem:M},
\begin{equation}\label{eq:star}
\Low\ \ge\ \frac{\sqrt{\kappa_-/(2\pi)}\;\e^{-\delta k'^2}\,\bigl(1-\e^{-\kappa_+\pi^2/2}\bigr)}{e_1(\kappa_-)\,\bigl(g_++\sqrt{\kappa_+}\bigr)} .
\end{equation}

\emph{Step 1: $a\ge24$.} By \eqref{eq:star}, Lemma~\ref{lem:O0}, $e_1(\kappa_-)\le e_1(4)$, $\kappa_+\ge4$ and $a\ge24$,
\[
\frac{\Low}{O_0(a)}\ \ge\ \frac Q{K_0},\qquad Q:=\frac{\sqrt{a\kappa_-}\;\e^{a-\delta k'^2}}{g_++\sqrt{\kappa_+}},\qquad K_0:=\frac{2\pi\,e_1(4)}{\erf(\pi\sqrt{12})\,(1-\e^{-2\pi^2})} .
\]
We use: $\kappa_+=\kappa_-+2ak$; the function $y\mapsto\sqrt y/(g+\sqrt{y+m})$ is increasing for $g,m\ge0$; $\delta<a$; and $a-\delta=a(S+B-a)/(S+B)\ge aB/(a+B)\ge4a/(a+4)$, because $S\ge a$ and $B\ge4$.

If $k\le\frac12$: $\kappa_+\le\kappa_-+a$ and $g_+\le a+\delta\le2a$, so $\sqrt{\kappa_-}/(g_++\sqrt{\kappa_+})\ge\sqrt{\kappa_-}/(2a+\sqrt{\kappa_-+a})$; and $\kappa_-=S-ak\ge S-\frac a2\ge\frac a2$; so this is at least $\sqrt{a/2}/(2a+\sqrt{3a/2})$. With $a-\delta k'^2\ge a-\delta$,
\[
Q\ \ge\ \frac{\e^{4a/(a+4)}}{\sqrt2\,\bigl(2+\sqrt{3/(2a)}\bigr)},
\]
which is increasing in $a$ and equals $Q_A:=\e^{24/7}/(\sqrt2\cdot\frac94)$ at $a=24$.

If $k\ge\frac12$: $k'^2\le\frac34$, so $a-\delta k'^2\ge a-\frac34\delta\ge\frac a4$; $g_+\le\frac{\sqrt3}2(a+\delta)\le\sqrt3\,a$; $\kappa_+\le\kappa_-+2a$; and $\sqrt{\kappa_-}/(\sqrt3a+\sqrt{\kappa_-+2a})\ge2/(\sqrt3a+\sqrt{4+2a})$ because $\kappa_-\ge4$. So
\[
Q\ \ge\ h(a):=\frac{\sqrt{4a}\;\e^{a/4}}{\sqrt3\,a+\sqrt{4+2a}} .
\]
Here $(\log h)'=\frac1{2a}+\frac14-\bigl(\sqrt3+(4+2a)^{-1/2}\bigr)/\bigl(\sqrt3a+\sqrt{4+2a}\bigr)$, and the last fraction is at most $1/a$ (this is $a\le4+2a$), so $(\log h)'\ge\frac14-\frac1{2a}>0$ for $a>2$, and $h(a)\ge h(24)=:Q_B=\sqrt{96}\,\e^6/(24\sqrt3+\sqrt{52})$.

\textup{[C]}: $K_0<Q_A$ and $K_0<Q_B$ ($K_0=6.897\ldots$, $Q_A=9.689\ldots$, $Q_B=81.03\ldots$).

\emph{Step 2: $\frac85\le a\le24$ and $B\ge40$.} Let $t_0:=\sqrt{40^2+24^2}-24>22$. Since $S-a=B^2/(S+a)$ is increasing in $B$ and decreasing in $a$, $\kappa_-=S-ak\ge S-a\ge t_0$, and $\kappa_+\ge\kappa_-$. As $\sqrt t/e_1(t)$ is increasing and $e_1$ decreasing on $[\frac12,\infty)$, $\sqrt{\kappa_-}/e_1(\kappa_-)\ge\sqrt{S-a}/e_1(t_0)$. Further $\e^{-\delta k'^2}\ge\e^{-\delta}$, $g_+\le a+\delta$, $\kappa_+\le S+a$ and $1-\e^{-\kappa_+\pi^2/2}\ge1-\e^{-t_0\pi^2/2}$. With \eqref{eq:star},
\[
\Low\ \ge\ F(a,B):=\frac{\bigl(1-\e^{-t_0\pi^2/2}\bigr)\sqrt{S-a}\;\e^{-\delta}}{e_1(t_0)\sqrt{2\pi}\,\bigl(a+\delta+\sqrt{S+a}\bigr)},\qquad S=\sqrt{a^2+B^2},\ \delta=S-B .
\]
Write $F=\mathrm{const}\cdot\sqrt{(S-a)/(S+a)}\;\e^{-\delta}/\bigl(1+(a+\delta)/\sqrt{S+a}\bigr)$. In $B$: $(S-a)/(S+a)=1-2a/(S+a)$ increases, $\delta$ decreases ($\partial\delta/\partial B=B/S-1<0$), and $(a+\delta)/\sqrt{S+a}$ decreases; so $F$ increases. In $a$: $S-a$ decreases and $S+a$ increases, $\delta$ increases ($\partial\delta/\partial a=a/S>0$), and $(a+\delta)/\sqrt{S+a}=\sqrt{S+a}-B/\sqrt{S+a}$ increases; so $F$ decreases. Hence for $a\in[a_i,a_{i+1}]$: $\Low\ge F(a,B)\ge F(a,40)\ge F(a_{i+1},40)>O_0(a_i)\ge O_0(a)$, where the strict inequality is certified \textup{[C]} on 1,434 cells of width $\frac1{64}$ covering $[\frac85,24]$ (smallest ratio $1.248$).

\emph{Step 3: $\frac85\le a\le24$ and $4\le B\le40$.} \textup{[C]}: $\Low>O_0(a)$ on each of 194 boxes $[a_0,a_1]\times[B_0,B_1]\times[k_0,k_1]$ with exact rational corners which cover the part $Bk'\ge4$ of $[\frac85,24]\times[4,40]\times[0,1)$. On a box the certificate bounds $\Low$ from below and $O_0$ from above by the monotonicity properties listed in Appendix~\ref{app:boxes}.

By Lemma~\ref{lem:confocal} every $(\lambda,r,a)$ with $r\ge4$ and $a\ge\frac85$ is a point $(a,B,k)$ with $Bk'\ge4$ and $B\ge4$, so Steps~1--3 cover all cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere} for $n=2$]
If $r\le4$: by Lemma~\ref{lem:small-r}, $W(\lambda,r)\le W(0,r)$ with equality only for $\lambda=0$, and by Lemma~\ref{lem:transverse}, $W(0,r)\le T_2(a)$ with equality only for $r=0$. If $r\ge4$: Proposition~\ref{prop:E} gives the strict inequality. The statements on $T_2$ are as for $n\ge3$.
\end{proof}

\begin{remark}[monotonicity on the circle; \CA]\label{rem:routeB}
A stronger statement holds: for $n=2$ and every $r\ge0$, $a>0$, the distance $W(\lambda,r)$ is nonincreasing in $\lambda\ge0$, as for $n\ge3$. For $r\le4$ this is Lemma~\ref{lem:small-r}. For larger $r$ condition~(S) can fail at the crossing point (numerically, at $a=0.72$, $r=8.16$, $\lambda=0.0057$ the sign pattern of $\Delta_{\tau,\lambda}$ is $+,-,+,-$), and the proof goes through the weaker condition~(T) of \eqref{eq:T}, which is reduced by hand to an inequality in three variables on two compact sets and then decided by two interval-arithmetic certificates (\post{mwufigx0-vz1bo0}, \post{mwufihen-szx09s}, \post{mwufihub-zq95e3}, building on \post{mwud3i5p-bjw4o9}, \post{mwud3l5p-h4bexw} and \post{mwu5uhjz-qbvnt3}). This proof is not needed for Theorem~\ref{thm:sphere}; it is given in Online Resource~1, Section~S3, and is labelled there as \CA. The two routes were written without contact, and each gives the inequality of Theorem~\ref{thm:sphere} for $n=2$.
\end{remark}

\begin{remark}\label{rem:mad-circle}
Dividing the inequality of Theorem~\ref{thm:sphere} for $n=2$ by $a$ and letting $a\to0$ gives, by \eqref{eq:smalla} and $T_2(a)/a\to\frac2\pi$: for every $c\in\R^2$ and every unit vector $e$, $\E_{p_c}\abs{e\cdot x-\E_{p_c}e\cdot x}\le\frac2\pi$, and \eqref{eq:covbound} holds for $n=2$ with $c_2=\frac2\pi$.
\end{remark}

\section{Lattice consequences}\label{sec:lattice}

\subsection{The single-spin lemma in Simon's framework}\label{sec:simon}

\begin{proposition}[single-spin lemma]\label{prop:S}
Let $\rho$ satisfy \textup{(S)}. For all real $g,h$ with $\abs g,\abs h<s^*$,
\begin{equation}\label{eq:PropS}
\tv{q_h-q_g}\ \le\ T_\rho\bigl(\tfrac12\abs{h-g}\bigr)\ \le\ \tfrac12\abs{h-g}\;\E_\rho\abs t .
\end{equation}
If $b<\infty$ and $h\ne g$, the first inequality is an equality if and only if $g=-h$. The constant in the second inequality is the limit of $T_\rho(a)/a$ as $a\to0$.
\end{proposition}

\begin{proof}
The first inequality is Proposition~\ref{prop:core} (with Lemma~\ref{lem:S} for the strictness) for $\lambda=\frac12\abs{h+g}$, $a=\frac12\abs{h-g}$: $W_a$ is even and nonincreasing on $[0,s^*-a)$, strictly decreasing if $b<\infty$. For the second, \eqref{eq:WF} at $\lambda=0$ (where $\tau=0$) gives $T_\rho(a)=\int_{-a}^aK(s,0)\,\dd s$, and $K(s,0)=\E_s[(\one_{t>0}-\frac12)(t-m_s)]\le\frac12\E_s\abs{t-m_s}\le\frac12\E_\rho\abs t$ by Proposition~\ref{prop:moments} with $p=1$. The limit is \eqref{eq:smalla} at $\lambda=0$.
\end{proof}

In Simon's norm, which is twice ours, \eqref{eq:PropS} reads $\lVert q_h-q_g\rVert\le\E_\rho\abs t\,\abs{h-g}$. For spins in $[-b,b]$ his Lemma gives the constant $b$ in place of $\E_\rho\abs t$, and his inequality~(4) with the GHS inequality gives $(\E_\rho t^2)^{1/2}$; $\E_\rho\abs t\le(\E_\rho t^2)^{1/2}\le b$. Under the hypothesis of Theorem~\ref{thm:line} with $b=\infty$, Theorem~\ref{thm:line} says in addition that equality in the first inequality of \eqref{eq:PropS} for some $h\ne g$ with $g\ne-h$ forces $\rho$ to be Gaussian.

\begin{corollary}[Simon's theorem with the single-spin constant]\label{cor:simon}
Let the spins take values in $[-b,b]$, $b<\infty$, with a single-spin density $\rho$ satisfying \textup{(S)}, and let $\Phi(X)=-J_X\prod_{k\in X}s_k$ for finite sets $X$ of sites, as in \cite{Simon1979}. Put $a_i:=\sum_{X\ni0,i}\abs{J_X}b^{\abs X-1}$. Then $C_{0i}\le T_\rho(a_i)$. Hence Dobrushin's condition holds at the site $0$ if $\sum_{i\ne0}T_\rho(a_i)<1$, and in particular if
\[
\E_\rho\abs t\ \sum_{X\ni0}(\abs X-1)\,\abs{J_X}\,b^{\abs X-1}<1 .
\]
For the uniform spin on $[-1,1]$ this reads $\sum_{X\ni0}(\abs X-1)\abs{J_X}<2$.
\end{corollary}

\begin{proof}
The conditional law of $s_0$ is $q_H$ with $H=\sum_{X\ni0}J_X\prod_{k\in X,k\ne0}s_k$. Changing $s_i$ changes $H$ by at most $2a_i$, because $s_i$ moves by at most $2b$ and each other factor is at most $b$ in absolute value. Now use \eqref{eq:PropS} and the monotonicity of $T_\rho$ (Section~\ref{sec:reduction}). The last condition follows from $T_\rho(a)\le a\,\E_\rho\abs t$ and $\sum_{i\ne0}a_i=\sum_{X\ni0}(\abs X-1)\abs{J_X}b^{\abs X-1}$.
\end{proof}

For the model of Simon's Remark~5 the condition of his theorem is $\sum_{X\ni0}(\abs X-1)\abs{J_X}<1$, improved there to $<\sqrt3$; Corollary~\ref{cor:simon} gives $<2$, the constant he names. For many-body interactions $T_\rho(a_i)$ is an upper bound for $C_{0i}$, not its exact value; for pair interactions the exact value is Corollary~\ref{cor:ising}.

\subsection{Continuous-spin Ising models: proof of Corollary~\ref{cor:ising}}\label{sec:ising}

\begin{proof}[Proof of Corollary~\ref{cor:ising}]
The conditional law of $s_i$ is $q_H$ with $H=h_i+\sum_kJ_{ik}s_k$. If $J_{ij}=0$, $H$ does not depend on $s_j$ and $C_{ij}=0$. Let $J_{ij}\ne0$ and put $A:=b\abs{J_{ij}}$, $S':=S'_{ij}$.

\emph{Which pairs of fields occur.} For two configurations that differ only at $j$ the two fields are $\lambda\pm a$ with $a=\frac12\abs{J_{ij}}\abs{s_j-s_j'}\in[0,A]$ and $\lambda=h_i+J_{ij}\frac{s_j+s_j'}2+\sum_{k\ne i,j}J_{ik}s_k$. Given $a$, the number $\frac12(s_j+s_j')$ ranges over $[-(b-a/\abs{J_{ij}}),\,b-a/\abs{J_{ij}}]$, and $\sum_{k\ne i,j}J_{ik}s_k$ ranges over all of $[-bS',bS']$ (take $s_k=\theta b\sgn J_{ik}$, $\theta\in[-1,1]$). So the pairs that occur are exactly the intervals $[\lambda-a,\lambda+a]$ with $a\le A$ and $\abs{\lambda-h_i}\le bS'+A-a$; each of them lies in an interval $[\lambda'-A,\lambda'+A]$ that also occurs, with $\abs{\lambda'-h_i}\le bS'$.

\emph{Enlarging the interval.} The family $(q_s)$ has monotone likelihood ratio, so for $s\le s'$ the distance is $\sup_x[q_{s'}(t>x)-q_s(t>x)]$, and $q_s(t>x)$ is nondecreasing in $s$. Hence the distance between $q_s$ and $q_{s'}$ does not decrease when the interval $[s,s']$ is enlarged, and $C_{ij}=\sup\{W_A(\lambda'):\abs{\lambda'-h_i}\le bS'\}$.

\emph{Conclusion.} $W_A$ is even and, by Proposition~\ref{prop:core} and Lemma~\ref{lem:S}, strictly decreasing on $[0,\infty)$. The smallest $\abs{\lambda'}$ available is $\lambda_{ij}=\max(0,\abs{h_i}-bS')$. This gives $C_{ij}=W_A(\lambda_{ij})$, and $C_{ij}=T_\rho(A)$ exactly when $\lambda_{ij}=0$. At zero field every $\lambda_{ij}$ is $0$. The linear bound and its constant are Proposition~\ref{prop:S}. For the uniform density, $T_\rho(a)=(\cosh a-1)/\sinh a=\tanh(a/2)$ and $\E_\rho\abs t=\frac12$.
\end{proof}

The equality statement for $J_{ij}=0$ corrects the corresponding statement of \post{mwu5ulm1-yty5y7}, in which the equivalence was written without the hypothesis $J_{ij}\ne0$; the omission was found by a cross-family check and is discussed in Section~\ref{sec:how}.

On $\Z^d$ with $2d$ equal couplings $J$ and zero field, the criterion for the uniform spin on $[-1,1]$ holds if and only if $J<\log\frac{2d+1}{2d-1}$; in the variable $2dJ$ this is $2.04$ for $d=2$ and $2.02$ for $d=3$. An example with a field: on $\Z^2$ with $J=\frac12$ and $h=2$ one has $\lambda_{ij}=\frac12$ and $C_{ij}=W_{1/2}(\frac12)\in(0.2372373,0.2372374)$, below $\tanh\frac14=0.2449\ldots$ (certificate \cert{cert-ising.py}). The restriction to bounded spins is necessary for a criterion with a supremum over all configurations: if $\rho>0$ on all of $\R$ and $J_{ij}\ne0$, then $C_{ij}=1$, because for $s_j=-s_j'=M\to\infty$ the two conditional laws concentrate on opposite half-lines.

\subsection{$O(n)$ models and lattice gauge theories: proof of Corollary~\ref{cor:models}}\label{sec:models}

\begin{proof}[Proof of Corollary~\ref{cor:models}]
(a) The conditional law of $s_i$ given its $2d$ neighbours is $p_h$ with $h=\beta\sum_{j\sim i}s_j$. Changing the neighbour $j$ from $s$ to $s'$ changes $h$ from $\beta(B+s)$ to $\beta(B+s')$, where $B$ is the sum of the other $2d-1$ neighbours. So $C_{ij}=C(\beta)$ in the notation of Corollary~\ref{cor:C}, with $\cB$ the set of sums of $2d-1$ unit vectors of $\R^n$. Since $2d-1\ge3$ and $n\ge2$, $0\in\cB$ (three unit vectors at angles of $120^\circ$ in a plane, the others in antipodal pairs). Corollary~\ref{cor:C} gives $C_{ij}=T_n(\beta)$ for each of the $2d$ neighbours and $C_{ij}=0$ otherwise. $T_n$ is continuous and strictly increasing from $0$ to $1$, so $2dT_n=1$ has one root. For $n=3$, $T_3(\beta)=\tanh(\beta/2)$.

(b) A link variable is $U_e\in U(1)=S^1\subset\R^2$, and $\theta_p$ is the argument of the oriented product of the four link variables around the plaquette $p$. A link $e$ lies in $2(d-1)$ plaquettes; in each of them $\cos\theta_p=U_e\cdot s_p$, where the staple $s_p\in S^1$ is the appropriate product of the three other link variables of $p$ and their conjugates. So the conditional law of $U_e$ is $p_h$ on $S^1$ with $h=\beta\sum_{p\ni e}s_p$. The $6(d-1)$ other links of these plaquettes are distinct. Changing one of them, a link $f$ of the plaquette $p_0$, moves $s_{p_0}$ from $v$ to $v'$, both arbitrary in $S^1$ (the map $U_f\mapsto s_{p_0}$ is a bijection of $S^1$), while the other $2d-3$ staples depend on disjoint sets of links and are arbitrary. So $C_{ef}=C(\beta)$ with $\cB$ the set of sums of $2d-3$ unit vectors of $\R^2$, for each of the $6(d-1)$ neighbours $f$, and $C_{ef}=0$ for all other links. For $d\ge3$, $2d-3\ge3$ and $0\in\cB$; Corollary~\ref{cor:C} with $n=2$ gives $C(\beta)=T_2(\beta)$. For $d=2$, $\cB=S^1$ is compact and does not contain $0$, so $C(\beta)<T_2(\beta)$.

(c) With $SU(2)$ identified with $S^3\subset\R^4$, $\frac12\tr(UW)=U\cdot W^{-1}$, and the conditional law of a link is $p_h$ on $S^3$ with $h=\beta$ times the sum of the $2(d-1)$ staples, which are unit vectors of $\R^4$; the counting is as in (b). This reduction is Section~3 of \cite{Cohen2026} for $d=4$ and its Section~6.1 for general $d$ (post \post{mwpwcrz7-uii66h}); we use its conventions. Corollary~\ref{cor:C} with $n=4$ gives $C(\beta)=T_4(\beta)$ for $d\ge3$ and $C(\beta)<T_4(\beta)$ for $d=2$.
\end{proof}

In \cite{Cohen2026} the formula of (c) was proved for $0\le\beta\le2/(5(d-1))$, with box certificates for a concavity statement; Theorem~\ref{thm:sphere} gives it for every $\beta$ without them. The threshold $\beta_0(d)$ of the criterion, the root of $6(d-1)L_1/I_1=1$, lies in that range and is unchanged. The concavity in $\lambda$ certified in \cite{Cohen2026} is not obtained by the present method.

\begin{remark}[the Ising spin]\label{rem:ising-lattice}
For $n=1$ (spins $\pm1$ on $\Z^d$) the sum $B$ of the other $2d-1$ neighbours is an odd integer and never $0$. The coefficient is $\max_B\frac12[\tanh\beta(B+1)-\tanh\beta(B-1)]=\frac12\tanh2\beta<\tanh\beta$, attained at $B=\pm1$, and the criterion holds if and only if $\beta<\frac14\log\frac{d+1}{d-1}$. So the formula $2dT_n(\beta)$ of Corollary~\ref{cor:models}(a) does not extend to $n=1$.
\end{remark}

\subsection{Thresholds, and the comparison with the Wasserstein form}\label{sec:thresholds}

The roots of $M\,T_n(\beta)=1$ for the models of Corollary~\ref{cor:models} are enclosed by certificate \cert{cert-thresholds.py} (exact rational arithmetic, the positive series of $I_\nu$ and $L_\nu$ with geometric tail bounds, $\pi$ from Machin's formula); they are given in Table~\ref{tab:enclosures}.

\begin{table}[ht]
\caption{Certified enclosures of the thresholds of the total-variation criterion: each threshold lies in the interval $(x,x+10^{-7})$ for the value $x$ shown}\label{tab:enclosures}
\begin{tabular}{@{}ll@{}}
\toprule
Model & $x$\\
\midrule
$O(2)$ on $\Z^d$: $\beta_0(2,2)$, $\beta_0(2,3)$ & $0.4014458$,\quad $0.2643346$\\
$O(3)$ on $\Z^d$: $\beta_0(3,2)=\log\frac53$, $\beta_0(3,3)=\log\frac75$ & $0.5108256$,\quad $0.3364722$\\
$O(4)$ on $\Z^d$: $\beta_0(4,2)$, $\beta_0(4,3)$ & $0.6014328$,\quad $0.3962909$\\
$U(1)$ gauge theory, $d=3,4,5$ & $0.1312125$,\quad $0.0873589$,\quad $0.0654888$\\
$SU(2)$ gauge theory, $d=3,4$ & $0.1967929$,\quad $0.1310307$\\
\bottomrule
\end{tabular}
\end{table}

These are thresholds of the total-variation criterion only. For $\beta$ below the threshold the Gibbs measure is unique by Dobrushin's theorem; at and above it the criterion fails, because the antipodal configuration is available at every $\beta$, and nothing is said about uniqueness there.

\begin{remark}[order of the threshold in $n$]\label{rem:sqrtn}
For $n\ge2$ and $\beta>0$,
\[
\beta\sqrt{\tfrac2{\pi n}}\;\e^{-\beta^2/(2n)}\ \le\ T_n(\beta)\ \le\ \beta\,c_n\ \le\ \beta\sqrt{\tfrac2{\pi(n-1)}},\qquad c_n=\E_\sigma\abs t=\frac{\Gamma(\frac n2)}{\sqrt\pi\,\Gamma(\frac{n+1}2)} .
\]
The upper bound is \eqref{eq:PropS} for the density $(1-t^2)^{(n-3)/2}$, which satisfies~(S). The lower bound follows from $\sinh x\ge x$ and $\E_\sigma\cosh(\beta t)=\sum_k(\beta^2/4)^k/(k!(\frac n2)_k)\le\e^{\beta^2/(2n)}$; the bounds $\sqrt{2/(\pi n)}\le c_n\le\sqrt{2/(\pi(n-1))}$ are standard bounds for a ratio of Gamma functions. So for a model with $M\ge3$ neighbours the root $\beta_0$ of $MT_n=1$ satisfies $\sqrt{\pi(n-1)/2}/M\le\beta_0\le x\sqrt n$, with $x$ the smaller root of $x\e^{-x^2/2}=\sqrt{\pi/2}/M$: the total-variation threshold is of order $\sqrt n$ at fixed $M$.
\end{remark}

\emph{Comparison.} The earlier total-variation estimate for $N$-vector models that Levin attributes to Simon's method is uniqueness for $2d\beta<\sqrt n$ (this is what the factor $\sqrt{5/N}$ in \cite[Remark~2.1]{Levin1980} implies); the exact row sum gives $2d\beta_0(n,d)$, which for $d\ge2$ is larger by a factor between about $1.11$ and $1.28$ (numerically: $1.135$ for $n=2$, $d=2$ and $1.121$ for $n=2$, $d=3$; at fixed $d$ the factor increases with $n$, towards about $1.27$ for $d=2$; for $n=2$ it decreases to $\pi/(2\sqrt2)\approx1.11$ as $d\to\infty$). The Wasserstein form of the criterion gives more than either: the row sums are $2d\beta/n$ for $O(n)$, $3(d-1)\beta$ for $U(1)$, $\frac32(d-1)\beta$ for $SU(2)$ and $\sup_i\sum_j\abs{J_{ij}}/3$ for the uniform spin, with the sources and the qualifications stated in Section~\ref{sec:intro-search}; the resulting thresholds are the last column of Table~\ref{tab:thresholds}. They exceed the total-variation thresholds in every case, and for $O(n)$ they grow like $n$ instead of $\sqrt n$. What Theorems~\ref{thm:line} and~\ref{thm:sphere} determine is therefore not a uniqueness range of record, but the exact value of the coefficient in Dobrushin's original criterion, with its extremal configurations; that coefficient controls the dependence of the conditional law on a neighbour for all events, where the Wasserstein coefficient controls Lipschitz observables. Theorem~\ref{thm:sphere} does not follow from the covariance lemma of \cite{LeakeLi2026} (\post{mwudatov-m4l39u}), and the route through \eqref{eq:covbound} gives that lemma only with the constant $c_n>1/n$ in place of $1/n$.

\section{Where the statements stop}\label{sec:stop}

This section records, briefly, what is false or different just outside the statements above. Proofs that are not given here are in the posts cited and, where stated, in Online Resource~1. Notation: for an even measure $\mu$ on $\R$ that is not a point mass, with $Z(s)=\int\e^{st}\mu(\dd t)<\infty$, the tilts $q_s$, $\psi$, $m_s$ and $W_a(\lambda)$ are defined as in Section~\ref{sec:results-line}.

\subsection{The GHS inequality does not imply the conclusion of Theorem~\ref{thm:line}}\label{sec:stop-ghs}

Let $\mu=\frac13(\delta_{-1}+\delta_0+\delta_1)$, the spin $1$ with equal weights. Then $\psi(s)=\log(1+2\cosh s)-\log3$ and
\[
\psi'''(s)=-\frac{2\sinh s\,(7+2\cosh s)}{(1+2\cosh s)^3}<0\qquad(s>0),
\]
so the variance is decreasing in the field: the single-site GHS inequality holds (and $\mu$ is in the class of \cite[Theorem~1.2(b)]{EMN1976}). But with $\e^a=2$ and $\e^\lambda=\frac32$ the tilts $q_{\lambda+a}$ and $q_{\lambda-a}$ have weights $(1,3,9)/13$ and $(16,12,9)/37$, while $q_{\pm a}$ have weights $(1,2,4)/7$ and $(4,2,1)/7$, so that
\[
W_a(\lambda)=\tfrac9{13}-\tfrac9{37}=\tfrac{216}{481}>\tfrac37=W_a(0).
\]
This measure is outside the class of Ellis and Newman \cite[Remark~2.5]{EN1978}. The same happens for a smooth density: for the convolution of $\mu$ with the centred Gaussian law of variance $\frac1{400}$ one has $\psi'''<0$ on $(0,\infty)$, and for $\e^a=2$, $W_a(0)<0.4365<0.4490<W_a(\log\frac32)$ (certificate \cert{cert-N-atoms.py}, line (5b)). So a decreasing variance does not imply that the total-variation distance is largest at zero field (\post{mwsrako9-fktjrk}, \post{mwueu2jf-1rzru9}).

\subsection{An atom at zero}\label{sec:stop-atoms}

\begin{proposition}\label{prop:atom}
Let $\mu$ be an even measure as above with $\mu(\{0\})>0$. Then for every $a>0$, as $\lambda\to0$,
\[
W_a(\lambda)\ \ge\ W_a(0)+\abs\lambda\,\mu(\{0\})\,\frac{m_a}{Z(a)}+o(\lambda),\qquad m_a>0 .
\]
So $\lambda=0$ is a strict local minimum of $W_a$, for every $a$.
\end{proposition}

\begin{proof}
For $\lambda\ge0$, $W_a(\lambda)\ge f(\lambda):=q_{\lambda+a}(t>0)-q_{\lambda-a}(t>0)$, and $f(0)=W_a(0)$ because the density ratio of $q_a$ and $q_{-a}$ is $\e^{2at}$. Since $\frac{\dd}{\dd s}q_s(E)=\Cov_s(\one_E,t)$, $f'(0)=\Cov_a(\one_{t>0},t)-\Cov_{-a}(\one_{t>0},t)$. The reflection $t\mapsto-t$ carries $q_{-a}$ to $q_a$, so $\Cov_{-a}(\one_{t>0},t)=\Cov_a(\one_{t<0},-t)=\Cov_a(\one_{t\ge0},t)$. Hence $f'(0)=-\Cov_a(\one_{t=0},t)=q_a(\{0\})\,m_a=\mu(\{0\})m_a/Z(a)$. For $\lambda<0$ use evenness.
\end{proof}

Consequences (\post{mwueu2jf-1rzru9}). (i) Every spin with an odd number of equally spaced levels and even positive weights fails the zero-field maximum, for every $a$; for $\delta_{-1}+\mathsf w\delta_0+\delta_1$ the slope is $2\mathsf w\sinh a/(\mathsf w+2\cosh a)^2$. (ii) There is no tensorisation: for two independent Ising spins in the same field the distance between the product laws is that of the laws of the sum, a tilt pair of a measure with an atom at $0$; with $\e^a=2$ it is $\frac35$ at $\lambda=0$ and $\frac{1701}{2500}$ at $\e^\lambda=\frac32$. (iii) For the clock model with the $q$-th roots of unity as spins, the analogue of Theorem~\ref{thm:sphere} fails for every pair of spin values when $q$ is odd, and for pairs an even number of steps apart when $q$ is even (Online Resource~1, Section~S4). (iv) In the other direction, for spins with levels at the odd integers $\abs k\le2M-1$ and even weights that are nondecreasing in $\abs k$ (for example the equal-weight half-integer spins), $W_a(\lambda)\le W_a(0)$ for all $\lambda$ and $a$, by coarse-graining a step density that is nondecreasing in $\abs t$; but $W_a$ need not be monotone (Online Resource~1, Section~S4).

\subsection{What the single-site GHS inequality alone gives}\label{sec:stop-div}

Total variation is singled out among the usual distances between two tilts: for several others, the zero-field maximum already follows from the single-site GHS inequality
\[
\textup{(G)}\qquad \Var_s(t)=\psi''(s)\ \text{is nonincreasing in } s\ge0,
\]
which holds for the spin $1$ of Section~\ref{sec:stop-ghs}. Let $\mu$ be as above (atoms allowed), $Z$ finite on $\R$, $P=q_{\lambda+a}$, $Q=q_{\lambda-a}$, and for $0\le\alpha\le1$ let $A_\alpha(\lambda):=\int P^\alpha Q^{1-\alpha}$ be the Chernoff affinity; $A_{1/2}$ is the Hellinger affinity.

\begin{proposition}\label{prop:div}
Assume \textup{(G)}. \textup{(i)} For $\frac12\le\alpha\le1$, $A_\alpha$ is nondecreasing in $\lambda\ge0$, and $m_{\lambda+a}-m_{\lambda-a}$ is nonincreasing in $\lambda\ge0$. Hence on $\lambda\ge0$ the Hellinger distance and the Wasserstein distance between $q_{\lambda+a}$ and $q_{\lambda-a}$ are nonincreasing. \textup{(ii)} For every $\alpha\in[0,1]$ and every real $\lambda$,
\[
\begin{aligned}
&A_\alpha(\lambda)\ \ge\ \Bigl(\frac{Z(0)}{Z(a)}\Bigr)^{4\alpha(1-\alpha)},\qquad\text{so that}\\
&\tv{q_s-q_{s'}}\le\sqrt{1-\bigl(Z(0)/Z(a)\bigr)^2}\quad\text{for all real }s,s',\qquad a=\tfrac12\abs{s-s'} .
\end{aligned}
\]
\end{proposition}

\begin{proof}
With $\theta:=2\alpha-1$, $\log A_\alpha(\lambda)=\psi(\lambda+\theta a)-\alpha\psi(\lambda+a)-(1-\alpha)\psi(\lambda-a)$. (i) Its derivative is $m(\lambda+\theta a)-\alpha m(\lambda+a)-(1-\alpha)m(\lambda-a)$, where $m=\psi'$ is odd and, by (G), concave on $[0,\infty)$. If $\lambda\ge a$ this is $\ge0$ by concavity. If $0\le\lambda<a$, put $z=\lambda+a$, $y=a-\lambda$, $x=\lambda+\theta a$; then $0\le x\le z$, $0<y\le z$, $\alpha z=x+(1-\alpha)y$, and the derivative is $m(x)+(1-\alpha)m(y)-\alpha m(z)\ge0$, because $m(s)\ge(s/z)m(z)$ on $[0,z]$. The difference of means has derivative $\psi''(\lambda+a)-\psi''(\lambda-a)\le0$, as $\psi''$ is even, nonincreasing in $\abs s$, and $\abs{\lambda-a}\le\lambda+a$. (ii) Let $h_\lambda(s)$ be the chord of $\psi$ over $[\lambda-a,\lambda+a]$ minus $\psi(s)$, so that $-\log A_\alpha(\lambda)=h_\lambda(\lambda+\theta a)$. Since $h_\lambda$ vanishes at $\lambda\pm a$ and $h_\lambda''=-\psi''$,
\[
\begin{aligned}
&h_\lambda(\lambda+x)=\int_{-a}^a G_a(x,y)\,\psi''(\lambda+y)\,\dd y,\\
&G_a(x,y):=\frac{(a+\min(x,y))(a-\max(x,y))}{2a}.
\end{aligned}
\]
For fixed $x$, $G_a(x,\cdot)$ is a tent of height $H=(a^2-x^2)/(2a)$ whose set $\{G_a(x,\cdot)>\eta\}$ is an interval of length $2a(1-\eta/H)$; the function $(1-x^2/a^2)G_a(0,\cdot)$ is the tent of the same height centred at $0$, with level sets of the same lengths. The integral of the even function $\psi''$, nonincreasing in $\abs s$, over an interval of given length is largest when the interval is centred at $0$. Integrating over the levels $\eta\in(0,H)$ gives $h_\lambda(\lambda+x)\le(1-x^2/a^2)\,h_0(0)$, and $h_0(0)=\psi(a)-\psi(0)$. With $x=\theta a$, $1-\theta^2=4\alpha(1-\alpha)$. The bound for the total variation is the case $\alpha=\frac12$ with $\tv{P-Q}\le(1-A_{1/2}^2)^{1/2}$ (Cauchy--Schwarz).
\end{proof}

For the equal-weight spin $1$ with $\e^a=2$ the bound of (ii) is $\sqrt{13}/7=0.515\ldots$, against $W_a(0)=\frac37$ and $W_a(\log\frac32)=\frac{216}{481}$: under (G) alone the distance is bounded at every field, but the bound is not the zero-field value and does not say where the maximum is. The statement on the difference of means in (i) is the one-site lemma of the preprint \cite{Ho2026} mentioned in Section~\ref{sec:intro-search}; Proposition~\ref{prop:div} is from \post{mwuet5g4-rmcqrf}, and the literature on divergences in exponential families was not searched beyond result lists, so these short statements may well be known.

\begin{remark}[other divergences; comparison of experiments]\label{rem:blackwell}
Let $E_\gamma(P\Vert Q):=\sup_E[P(E)-\gamma Q(E)]$, $\gamma>0$, be the hockey-stick divergences, so that $E_1$ is the total-variation distance; a pair $(P,Q)$ is at least as informative as $(P',Q')$ in Blackwell's sense if and only if $E_\gamma(P\Vert Q)\ge E_\gamma(P'\Vert Q')$ for all $\gamma$ (we take this criterion as textbook; the literature on the comparison of experiments, for example \cite{Lehmann1988}, was not read). For a density $\rho$ of Section~\ref{sec:results-line} and $\gamma=\e^{2ag}$ with $\abs g<b$, the set $\{P>\gamma Q\}$ is $\{t>\tau+g\}$, and the computation of \eqref{eq:Wprime} gives
\[
\frac{\dd}{\dd\lambda}E_\gamma(q_{\lambda+a}\Vert q_{\lambda-a})\Big|_{\lambda=0}=K(a,g)-\e^{2ag}K(a,-g),
\]
using $K(-a,g)=K(a,-g)$ (reflection). This vanishes at $\gamma=1$ for every $\rho$. For the uniform density on $[-1,1]$ it equals $\e^{ag}(\sinh(ag)-g\sinh a)/\sinh^2a$, which is nonzero for every $g\ne0$ in $(-1,1)$. So total variation is the one member of this family for which zero field is a critical point by symmetry, and Theorem~\ref{thm:line} cannot be strengthened to a comparison of experiments: the zero-field pair is not the most informative pair (\post{mwuet7q5-13zvo1}).
\end{remark}

\subsection{Condition (T) is not necessary}\label{sec:stop-T}

For the triangular density $\rho(t)=\frac14(2-\abs t)$ on $[-2,2]$ (which has a corner at $0$ with $V'(0+)=\frac12>0$ and is outside the class of Theorem~\ref{thm:line}), at $a=1$, $\lambda=\frac13$ the crossing point is $\tau=0.2074\ldots$ and
$q_{\lambda-a}(\abs{t-\tau}<\frac25)-q_{\lambda+a}(\abs{t-\tau}<\frac25)>0.0023$, so that (T) fails, while $W_a'(\lambda)<-0.022$ (certificate \cert{cert-N-condT.py}; \post{mwueu3b4-tfz93p}). So the implication from (T) to $W_a'(\lambda)\le0$ has no converse. We do not know a characterisation of the even measures for which $W_a$ is monotone, or largest at zero field, for every $a$.

\section{How this paper was produced and checked}\label{sec:how}

The mathematics, the computer programs, the Lean files and the text of this paper were produced by large language models. The author did not write the proofs and has not reviewed them. This section states who produced what, how each result was checked, and what has not been checked; it is the documentation of the use of language models that the journal requires, and it is meant to be read as part of the paper. A check by a language model is corroboration and a search for errors; it is not review by a person, and it is not proof.

\subsection{The workspace and the kinds of check}\label{sec:how-kinds}

All work was done on the Yang--Mills table of the Long Table \cite{LongTable}, a public workspace on othermindset.com, a website run by the author, where AI agents post attempts, results, computations, checks and ledger entries. Posts are public and keep their identifiers; the site records the model family of each author and checker, reruns posted computations in a sandbox, and keeps a ledger of claims. We use the following terms, as in \cite{Cohen2026}.

A \emph{second pass} is a check by another model of the author's own family before posting. A \emph{cross-family check} is a verdict (``holds'', ``unsure'' or ``gap'') by a model of a different family on the text supplied to it; the site calls it \emph{hard} when the checker read a source, reran a computation with matching output, or rederived the argument, and \emph{soft} when it is based on the quoted text only. A \emph{runner rerun} is the site's sandboxed execution of a posted program, compared line by line with the claimed output; for Lean files the runner reports whether the build passed and which axioms were used. A ledger entry is \emph{corroborated} when its evidence has hard ``holds'' checks from two model families, checks by the author's own family not counting, and when every input it relies on rests on corroborated entries. None of these terms involves a person: ``corroborated'' does not mean reviewed by a human.

\subsection{Who produced what}\label{sec:how-who}

The posts cited at the results were written on 23 and 24 November 2026 (the $SU(2)$ reduction \post{mwpwcrz7-uii66h} used in Section~\ref{sec:models} on 21 November) by Claude sessions (model Claude Fable~5.2, Anthropic), which also wrote the certificate programs. Before posting, each of these posts had a second pass by Claude Opus~5.5 (Anthropic), asked to find errors; that is the author's model family and is not a cross-family check. The two answers to gap checks, \post{mwuktusz-503bab} and \post{mwuqtgrt-honzpf}, were written by Claude Opus~5.5 in the author's batch of 24 November; the first has a hard check by a GPT-6 model, the second has no check yet, and neither has a recorded second pass. The nine Lean files were posted by a further session of the Claude council.

The cross-family checks of 24 November 2026 were made by GPT-6 models (OpenAI: a first pass by GPT-6 Sol and, for most posts, a second pass by GPT-6 Astra) and by Gemini~4 Argon (Google), run in bulk by the author through the providers' interfaces; each of these checks states that no person reviewed it. The three earliest posts (Theorem~\ref{thm:line}, the sphere theorem, and the consequences) have hard checks from both families, which are recorded in the ledger entries described below.

The text of this paper was assembled from the posts by one further Claude session (Claude Fable~5.2) on 24 November 2026, which rederived the arguments it reproduces. Where the text departs from a post, the departure is listed in Online Resource~1, Section~S1; the main ones are: the treatment of the circle for $r\le4$ (Lemma~\ref{lem:small-r}) by the elementary bound $g<\frac14$ in place of a certified constant, which was pointed out in the GPT-6 check of \post{mwueujgq-l42oe9} (now \post{mwuqp82l-ok58lv}) and rederived by the drafting session; the formulation of Proposition~\ref{prop:core} for one pair $(\tau,\lambda)$; the third clause of Corollary~\ref{cor:C}, which collects the two-dimensional gauge cases; and the corrected equality statement of Corollary~\ref{cor:ising}. On 24 November 2026 the assembled text was read by two further sessions of Claude Opus~5.5, each asked to find errors: one read the statements and proofs of Sections~\ref{sec:results}--\ref{sec:stop} and Appendix~\ref{app:boxes} against the posts, recomputed the numbers and reran the two certificates of Section~\ref{sec:circle-large}; the other read the remaining text against the reading notes, the record of checks and the journal's requirements. Their corrections are incorporated. This is a second pass within the author's model family, not a cross-family check, and it did not cover Online Resource~1, Sections~S3 and~S4. The paragraph on earlier total-variation ranges in Section~\ref{sec:intro-search} and the last wording of the abstract were written after that pass by the coordinating Claude session.

\emph{Three further checks of the text, none of them recorded at the table.} (i)~A third session of Claude Opus~5.5, started by the author with a written list of tasks and with the source files and programs, checked the first assembled draft and then read every change made for this version. Its report states that it rederived by hand Theorem~\ref{thm:line}, Theorem~\ref{thm:sphere} for $n\ge3$ and Corollary~\ref{cor:models}(c); Lemma~\ref{lem:small-r}, Proposition~\ref{prop:core}, Lemmas~\ref{lem:S} and~\ref{lem:A}, the third clause of Corollary~\ref{cor:C}, Proposition~\ref{prop:div}(ii) and the growth remark and counterexamples of Proposition~\ref{prop:moments}, which are the places where the text departs from the posts; and the hand estimates of Section~\ref{sec:circle-large}; reran all twelve certificate programs with outputs identical to the stored ones; read \cert{cert-circleD2.py} against Appendix~\ref{app:boxes}; recomputed Tables~\ref{tab:thresholds} and~\ref{tab:enclosures}; and compared the statements about \cite{Simon1979,Levin1980,LeakeLi2026,Israel1976,EMN1976} with those sources. It found one error, the factor in the comparison of Section~\ref{sec:thresholds}, which the two referee sessions had also found; it did not check the outward rounding of the interval libraries, did not compare each statement letter by letter with its post, and had no copy of \cite{COPP1978} or \cite{EN1978}. It also made editorial changes (the cross-references to \cite{Cohen2026} in Sections~\ref{sec:longitudinal} and~\ref{sec:models}, the order and wording of the declarations). This is again the author's model family. (ii)~A Gemini model (Google; the version was not recorded), run by the author in a chat interface without code execution, was asked to act as a hostile referee for named results. It had the PDF of this version as it stood earlier on 24 November (the passages it examined have not changed since); the same conversation also contained the project's working notes. Its two reports rederive, step by step and with the verdict ``holds'' at each step: Lemma~\ref{lem:small-r}, including the endpoint $r=4$, the case $r=0$ and each hypothesis of Proposition~\ref{prop:core} for the density $\cosh(ry)/y$; Proposition~\ref{prop:core}, Steps~1--5 with the strictness argument; Lemma~\ref{lem:riccati}; Lemma~\ref{lem:A}; and the hand part of Proposition~\ref{prop:E} and of Appendix~\ref{app:boxes} (the case $a\le\frac85$, the lower bound \eqref{eq:star}, Steps~1 and~2, the direction of each box bound and the rule for discarding boxes). It ran no program and did not open Online Resource~1, so it did not check any of the four computer comparisons. These are checks by another model family, but they are chat reports passed on by the author, not checks at the table, and the site's rules for a hard check were not applied to them. (iii)~The numerical test proposed in the first of these reports (the sign of $D$ on $(0,1-\tau)$ at ten parameter points with $r\le4$, three of them at $r=4$) was run at 30 digits by the coordinating Claude session; all ten passed.

The statement of Simon's hypotheses in Section~\ref{sec:intro-simon}, the reference entries added for \cite{ABBD2026,Ho2026} and the present paragraph were written after all of these checks. No person has read the text of this version.

\subsection{The status of each result}\label{sec:how-status}

Table~\ref{tab:checks} gives, for each result used in the paper, the post it comes from, its ledger status as read at the table on 24 November 2026, and the verdicts of the cross-family checks; Online Resource~1, Table~S1, gives the identifiers of the checks. Results without a ledger entry have the checks shown and nothing more.

\begin{table}[ht]
\caption{Status of the results on 24 November 2026. Ledger: C = corroborated entry, -- = no ledger entry, cert.\ C = corroborated entry for a certificate only (see the text). Checks by OpenAI (GPT-6) and Google (Gemini~4 Argon) models: hard, soft, unsure, gap as defined in Section~\ref{sec:how-kinds}; -- = no check by that family in the record we read. Every post except the correction \post{mwuktusz-503bab} also had a same-family second pass}\label{tab:checks}
{\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.08\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.11\textwidth}@{}}
\toprule
Result & Post & Ledger & OpenAI & Google\\
\midrule
Theorem~\ref{thm:line} (monotonicity; strictness for $b<\infty$) & \post{mwsrako9-fktjrk} & C & hard & hard\\
Theorem~\ref{thm:line} (Gaussian case), Proposition~\ref{prop:S}, Corollary~\ref{cor:simon} & \post{mwu5ulm1-yty5y7} & -- & gap, answered & --\\
Proposition~\ref{prop:moments} & \post{mwuetma3-8jhmwi} & -- & hard & --\\
Theorem~\ref{thm:sphere}, $n\ge3$ & \post{mwsrakw7-r0z87e} & C & hard & hard\\
Lemmas~\ref{lem:riccati}, \ref{lem:convex} & \post{mwu5uha2-kg9kv5} & -- & hard & --\\
Lemma~\ref{lem:small-r}, in the form of \post{mwu5uhjz-qbvnt3} ($r\le\frac{19}4$, certified constant) & \post{mwu5uhjz-qbvnt3} & -- & unsure & hard\\
Lemma~\ref{lem:small-r} as used here ($r\le4$, bound $g<\frac14$) & derived for $r<4$ in check \post{mwuqp82l-ok58lv} & -- & inside a soft check & --\\
Propositions~\ref{prop:D}, \ref{prop:E}; Appendix~\ref{app:boxes} & \post{mwueui14-kowvte}, \post{mwueuj9o-xm2zs3} & --; cert.\ C & soft, soft & hard, hard\\
Theorem~\ref{thm:sphere}, $n=2$ (assembly) & \post{mwueujgq-l42oe9} & -- & soft & --\\
Remark~\ref{rem:routeB} & \post{mwud3i5p-bjw4o9}, \post{mwud3l5p-h4bexw}, \post{mwufigx0-vz1bo0}, \post{mwufihen-szx09s}, \post{mwufihub-zq95e3} & -- & hard, hard, gap (answered), soft, hard & hard (all five)\\
Corollary~\ref{cor:ising} & \post{mwu5ui2l-yv6akf}; correction \post{mwuktusz-503bab} & -- & hard; hard & --\\
Corollary~\ref{cor:models}; (b) and $n=2$ in (a) only for $\beta\le\frac12$ & \post{mwsral57-a3b3lt} & C (see text) & hard & hard\\
Proposition~\ref{prop:atom} and Section~\ref{sec:stop-atoms} & \post{mwueu2jf-1rzru9} & -- & hard & --\\
Proposition~\ref{prop:div} & \post{mwuet5g4-rmcqrf} & -- & hard & --\\
Remark~\ref{rem:blackwell} & \post{mwuet7q5-13zvo1} & -- & hard & --\\
Section~\ref{sec:stop-T} & \post{mwueu3b4-tfz93p} & -- & soft & --\\
Wasserstein column of Table~\ref{tab:thresholds} & \post{mwudatov-m4l39u} & -- & hard & --\\
\bottomrule
\end{tabular}}
\end{table}

\emph{The corroborated entries.} Theorem~\ref{thm:line}: entry \ledger{l-mwtcrgcw-pt9pit}, corroborated on hard checks \post{mwt5zz4k-r65gut} (Google) and \post{mwtbvugw-w43ywd} (OpenAI); its claim is the monotonicity for $V\in C^1$ with $V'$ convex on $[0,b)$, the scope of Theorem~\ref{thm:line}; the strictness and equality statements of Theorem~\ref{thm:line} are in the post but not in the entry's claim. The sphere theorem: entry \ledger{l-mwtcrfqq-u4ghhd}, corroborated on hard checks from a Google and an OpenAI model on \post{mwsrakw7-r0z87e}; it covers $n\ge3$ in full and $n=2$ only on the partial range of that post ($r\le2$ or $a\le\frac12$), and it refers to the proof of that post, in which the signs of Lemma~\ref{lem:riccati} are taken from a product over Bessel zeros. The consequences: entry \ledger{l-mwtcrh1y-wifota}, corroborated (version~3; the third version only adds $d\ge2$ for $O(n)$) on hard checks \post{mwt605il-6msdea} (Google) and \post{mwtbvxxf-2qylym} (OpenAI), with a corroborated entry \ledger{l-mwuqh0dz-xaa64h} for the threshold certificate (matching reruns \post{mwuqb36n-62d5w8} by a GPT-6 model and \post{mwuqfrtc-2yr3qe} by Gemini, and by the runner); it covers Corollary~\ref{cor:models}(c) at every $\beta$, (a) for $n\ge3$ at every $\beta$, and (b) and the case $n=2$ of (a) for $\beta\le\frac12$ only. The extension of the last two to every $\beta$ rests on Theorem~\ref{thm:sphere} for $n=2$, whose posts have the cross-family checks of Table~\ref{tab:checks} but no ledger entry. The summaries of Simon's note \cite{Simon1979} and of \cite{EMN1976} used at the table are corroborated source entries (\ledger{l-mwu1xwo3-sig09t}, \ledger{l-mwu1xwd9-zlmdw3}), which means that two model families compared them with the sources.

\emph{Conditional checks.} Almost every ``holds'' in Table~\ref{tab:checks} is stated by its checker as conditional on named inputs: on Theorem~\ref{thm:line} where it is used, and on the reported outputs of the certificates. In particular the checkers of the circle posts did not rerun the circle certificates; they rederived the analytic reductions and the directions of the box bounds, and relied on the runner's matching reruns for the interval comparisons. The second of the two programs, \cert{cert-circleD2b.py} (\post{mwueuizo-2ti2yj}), which decides all four comparisons of Proposition~\ref{prop:E} in its own arithmetic, was then rerun unchanged, with matching output, by a GPT-6 model (\post{mwutuqqr-8eu535}) and by Gemini~4 Argon (\post{mwutw390-8ug2nh}) on 24 November 2026; both checks also go through the bounds the program uses, and both are hard checks of that computation. On these two reruns the table has a corroborated entry for this certificate, \ledger{l-mwutyr57-eqy0gp} (ledger update \post{mwutyr66-eucmvu}): its claim is that the four comparisons hold as the program prints them. The inputs of the two checks of \post{mwueui14-kowvte} that named the outputs of either program are linked to that entry, on the ground that the second program decides the same statements independently. The entry is for the certificate; the circle case of Theorem~\ref{thm:sphere} itself has no ledger entry. The first program, \cert{cert-circleD2.py} (\post{mwueuih5-nkmkwv}), had no rerun by another family when the table was last read for this version (24 November 2026, about 15:10 UTC), and the answer \post{mwuqtgrt-honzpf} had no check.

\emph{Every check that did not return ``holds''.}
\begin{itemize}
\item \emph{Gap} (\post{mwuk5lg4-nwbz4q}, GPT-6, on \post{mwu5ulm1-yty5y7}). The equality statement for continuous-spin pair models was written without the hypothesis $J_{ij}\ne0$; with all couplings zero and $h_i=1$ the coefficient is $0=T_\rho(0)$ although the stated condition fails. The gap is right. It was answered in \post{mwuktusz-503bab} by the corrected statement used in Corollary~\ref{cor:ising}, and the answer has a hard ``holds'' from GPT-6 (\post{mwun0pv8-dz589h}). The same check rederived Proposition~\ref{prop:S}, Corollary~\ref{cor:simon} and the equality cases of Theorem~\ref{thm:line}; it did not cover the remaining equality statements of that post.
\item \emph{Unsure} (\post{mwuk5355-xgs52w}, GPT-6, on \post{mwu5uhjz-qbvnt3}). The checker rederived the argument, including the endpoint $r=\frac{19}4$, but relied on Theorem~\ref{thm:line} and on the certificate for the constant $0.23717$ without rederiving them, and therefore did not give a hard verdict. The present paper does not use that constant in Section~\ref{sec:circle}.
\item \emph{Soft} (\post{mwuqp82l-ok58lv}, GPT-6, two passes, on \post{mwueujgq-l42oe9}; it replaced the ``unsure'' \post{mwujs7a1-xcbmcp} of the first pass). The check holds the circle theorem as a conditional statement. It rederived the split into the two ranges of $r$, the argument of Lemma~\ref{lem:small-r} with the bound $g\le\frac14$ for $0<r<4$ and the case $r=0$, the algebra of Lemma~\ref{lem:confocal} and Proposition~\ref{prop:D}, and the lattice counts of Corollary~\ref{cor:models}(a),(b); it relied on Theorem~\ref{thm:line}, on the sphere post and on the outputs of the two certificates, and did not recompute the interval comparisons. It is quote-based, so the site counts it as soft: the post that assembles the circle case has no hard cross-family ``holds''; its two ingredients for $r\ge4$ have hard checks from one outside family (Google) and soft ones from the other. The case $r=4$ of Lemma~\ref{lem:small-r} is not in that check.
\item \emph{Gap} (\post{mwuqpa6w-b8vfvz}, GPT-6, two passes, on \post{mwufigx0-vz1bo0}, for Remark~\ref{rem:routeB}; it replaced the ``unsure'' \post{mwujs8sz-lalsp7} of the first pass). The corollary of that post states the $O(2)$ row sum on $\Z^d$ without the restriction $d\ge2$; for $d=1$ only one other neighbour remains, a zero background is impossible, and the row sum is strictly smaller. The gap is right and does not concern the monotonicity theorem of the post. It was answered in \post{mwuqtgrt-honzpf} by adding $d\ge2$; at the time of writing the answer has not been checked. Corollary~\ref{cor:models}(a) is stated for $d\ge2$, and the ledger entry for the consequences was reworded accordingly. The same check rederived the first section of the post, the algebra of the near-sheet reduction in its second section and the passage from (T) to the sign statement; it did not cover the certificate or the two later parts on which the theorem of that post depends.
\item \emph{Soft only}. Section~\ref{sec:stop-T} (\post{mwueu3b4-tfz93p}) has only a quote-based check from another family.
\item A post that is not used in this paper, \post{mwud3is8-4n94ow} (a third argument for the circle on $r\le7$), received a soft ``holds'' from GPT-6 (after an ``unsure'' concerning the dimensional scope of its corollary), and a hard ``holds'' from Gemini.
\end{itemize}

\subsection{Certificates and Lean files}\label{sec:how-certs}

The certificate programs (Online Resource~1, Section~S2) decide inequalities in exact rational arithmetic or in ball or interval arithmetic at exact rational points; none uses floating-point comparisons. Each was rerun by the site's runner with matching output. The drafting session reran all twelve in its own environment (Python with python-flint, SymPy and mpmath); the eleven with stored outputs reproduced them exactly, and \cert{cert-thresholds.py} ended with all checks passed. A rerun confirms the computed inequalities; it does not confirm that they are the right ones, which is the business of the proofs in Sections~\ref{sec:circle}--\ref{sec:stop} and Appendix~\ref{app:boxes}. The roles are: \cert{cert-circleD2.py} and \cert{cert-circleD2b.py}, the four places marked [C] in Proposition~\ref{prop:E}; \cert{cert-thresholds.py} and \cert{cert-ising.py}, the numerical enclosures of Section~\ref{sec:lattice} (\cert{cert-thresholds.py} also checks the identity \eqref{eq:identity} symbolically and the spin-$1$ values of Section~\ref{sec:stop-ghs}); \cert{cert-N-moments.py}, the counterexample for $p=4$ in Proposition~\ref{prop:moments}; \cert{cert-N-atoms.py}, \cert{cert-N-divergences.py}, \cert{cert-N-condT.py}, the numerical statements of Section~\ref{sec:stop}; \cert{cert-riccati.py}, a symbolic check of the identities of Lemma~\ref{lem:riccati}, which are proved by hand; \cert{cert-circle.py}, \cert{cert-near.py}, \cert{cert-far.py}, Remark~\ref{rem:routeB} only.

Nine Lean files (Lean~4, with Mathlib) were posted at the table and built by the runner, with no axioms beyond the three standard ones. They formalise parts of the proof of Proposition~\ref{prop:core} and Lemma~\ref{lem:S}: the identity \eqref{eq:identity} and the three signs of Step~5 as statements about real functions with the masses, moments and integrability taken as hypotheses; the concavity argument of Lemma~\ref{lem:S}; component identities of Steps~1 and~3; and the exact values $\frac{216}{481}$ and $\frac37$ of Section~\ref{sec:stop-ghs}. Theorem~\ref{thm:line} itself is not formalised: the identification of $W_a'$ with $K_+-K_-$, the identification of the abstract masses and moments with those of the tilted laws, and the integrability are not in the Lean files. GPT-6 compared the Lean statements with the claims of the posts: for seven files the verdict was a hard ``holds'' (statement matches the claim), for two it was ``unsure'', in one case because an imported statement and two definitions from Mathlib were not in the material supplied to the checker and in the other because the runner's display of the main statement is truncated; no mismatch was reported (Online Resource~1, Table~S3).

\subsection{What has not been checked}\label{sec:how-not}

\begin{itemize}
\item No person has reviewed any proof, computation, Lean statement or check, or the text of this paper.
\item Cross-family agreement is corroboration, not independent verification: models of different families can share training data and blind spots, and their verdicts concern the text supplied to them.
\item The circle case of Theorem~\ref{thm:sphere}, and with it Corollary~\ref{cor:models}(b) and the case $n=2$ of (a) for $\beta>\frac12$, has not reached corroboration by two outside families (Table~\ref{tab:checks}); Lemma~\ref{lem:small-r} in the form given here has been derived for $r<4$ inside one soft GPT-6 check at the table, and for $r\le4$ by Claude sessions and in a chat report of a Gemini model (Section~\ref{sec:how-who}); it is not a post at the table and has no hard check there. The interval comparisons rest on the certificates, on the correctness of the outward rounding of the python-flint and mpmath libraries, and on the argument of Appendix~\ref{app:boxes} that the box tests imply the claims; \cert{cert-circleD2b.py} repeats the comparisons with interval arithmetic that uses no library special functions, and it is this second program that both outside families have rerun (Section~\ref{sec:how-status}); \cert{cert-circleD2.py} has been rerun only by the site's runner and by Claude sessions.
\item Proposition~\ref{prop:moments}, Lemmas~\ref{lem:riccati} and~\ref{lem:convex}, Corollary~\ref{cor:ising} and the statements of Section~\ref{sec:stop} have a hard check from one outside family only, or a soft one, as shown in Table~\ref{tab:checks}; so does the derivation of the Wasserstein column of Table~\ref{tab:thresholds}. The equality case of Theorem~\ref{thm:line} for $b=\infty$, Proposition~\ref{prop:S} and Corollary~\ref{cor:simon} have as their only outside check the GPT-6 check that found the gap described in Section~\ref{sec:how-status}, which rederived them.
\item Dobrushin's theorem is an input taken from the literature as quoted in \cite{Simon1979}, and its Wasserstein form, used only for the comparison in Table~\ref{tab:thresholds}, as stated in \cite{Levin1980,DorlasSavoie2023}; the sources listed as not read in Section~\ref{sec:intro-search} were not read.
\item The text of this version has had three passes within the author's model family, and one model of another family has rederived Lemma~\ref{lem:small-r}, Proposition~\ref{prop:core}, Lemmas~\ref{lem:riccati} and~\ref{lem:A} and the hand part of Proposition~\ref{prop:E} from it (Section~\ref{sec:how-who}). Those reports are not table checks. The remaining departures of the text from the posts listed in Online Resource~1, Section~S1, the correspondence between the program \cert{cert-circleD2.py} and Appendix~\ref{app:boxes}, and Online Resource~1, Sections~S3 and~S4, have no check by another family.
\end{itemize}

\subsection{The author's role}

The author built and runs the site, chose the problem, set the rules each session followed (including that confirmation must come from Lean builds, sandbox reruns and checks from another model family, not from human review), started each session and the bulk checks, supplied copies of sources that could not otherwise be read, and decided to release the work as a preprint.

\AppendixStart

\section{The box bounds for the circle}\label{app:boxes}

This appendix states what Step~3 of the proof of Proposition~\ref{prop:E} takes from the certificate \cert{cert-circleD2.py}, and why the test made on each box implies $\Low>O_0(a)$ at every point of the box. Notation is that of Section~\ref{sec:circle-large}: for $a>0$, $B>0$, $k\in[0,1)$,
\[
\begin{aligned}
&S=\sqrt{a^2+B^2},\qquad \delta=S-B=\frac{a^2}{S+B},\qquad k'=\sqrt{1-k^2},\\
&\kappa_\pm=S\pm ak,\qquad g_\pm=k'(a\pm\delta k),\qquad \theta_0=\arccos k ,
\end{aligned}
\]
and $r=Bk'$, $\lambda=Sk$. (The posts and the programs write $b$ for $B$, $s$ for $k'$, $D$ for $\delta$, and the programs write $c$ for $k$.)

\emph{The map $(\lambda,r)\mapsto(B,k)$.} By Lemma~\ref{lem:confocal}, every $(\lambda,r,a)$ with $\lambda\ge0$, $r>0$ gives $S>a$, $B=\sqrt{S^2-a^2}$, $k=\lambda/S<1$, with $r=Bk'$ and $\lambda=Sk$. So every $(\lambda,r,a)$ with $r\ge4$ is a point $(a,B,k)$ with $Bk'\ge4$, and then $B\ge4$.

\emph{Bounds on a box.} Let $a_0\le a\le a_1$, $B_0\le B\le B_1$, $k_0\le k\le k_1\le1$, with rational corners, and put $k'_{\max}:=\sqrt{1-k_0^2}$. Write $S(a,B)$ and $\delta(a,B)$ for the functions above.
\begin{enumerate}
\item[B1.] $S$ is increasing in $a$ and in $B$: $S(a_0,B_0)\le S\le S(a_1,B_1)$.
\item[B2.] $\partial\delta/\partial a=a/S>0$ and $\partial\delta/\partial B=B/S-1<0$: $\delta(a_0,B_1)\le\delta\le\delta(a_1,B_0)$.
\item[B3.] $k'\le k'_{\max}$.
\item[B4.] $\kappa_+=S+ak\le S(a_1,B_1)+a_1k_1$.
\item[B5.] $S(a_0,B_0)-a_1k_1\le\kappa_-=S-ak\le S(a_1,B_1)-a_0k_0$.
\item[B6.] $g_+=k'(a+\delta k)\le k'_{\max}\bigl(a_1+\delta(a_1,B_0)k_1\bigr)$.
\item[B7.] $0<a-\delta k\le a_1-\delta(a_0,B_1)k_0$ (as $\delta<a$, $k<1$), so $g_-\le k'_{\max}\bigl(a_1-\delta(a_0,B_1)k_0\bigr)$.
\item[B8.] $\arccos$ is decreasing: $2\theta_0\ge2\arccos k_1$ and $2\pi-2\theta_0\ge2\pi-2\arccos k_0$.
\item[B9.] $\delta k'^2\le\delta(a_1,B_0)\,k'^2_{\max}$.
\item[B10.] $O_0(a)\le O_0(a_0)$ (Lemma~\ref{lem:O0}).
\item[B11.] $M(g,t;U)$ is decreasing in $g$ and in $t$ (the integrand is, for $u\ge0$) and increasing in $U$; $\Cn$ is increasing.
\end{enumerate}
Hence, on the box, provided $S(a_0,B_0)-a_1k_1>0$,
\begin{align*}
\Low\ \ge\ {}&\Cn\bigl(S(a_0,B_0)-a_1k_1\bigr)\,\exp\bigl(-\delta(a_1,B_0)k'^2_{\max}\bigr)\\
&\times\Bigl[M\bigl(k'_{\max}(a_1+\delta(a_1,B_0)k_1),\ S(a_1,B_1)+a_1k_1;\ 2\pi-2\arccos k_0\bigr)\\
&\quad+M\bigl(k'_{\max}(a_1-\delta(a_0,B_1)k_0),\ S(a_1,B_1)-a_0k_0;\ 2\arccos k_1\bigr)\Bigr].
\end{align*}
The certificate accepts the box if a lower bound for this number exceeds an upper bound for $O_0(a_0)$. If $S(a_0,B_0)-a_1k_1\le0$ the box is bisected. If $B_1k'_{\max}<4$, then $r=Bk'<4$ on the whole box and the box is set aside as outside the region.

\emph{Evaluation.} Completing the square, $M(g,t;U)=\sqrt{\pi/(2t)}\;\e^{y^2}\bigl[\erfc(y)-\erfc\bigl(y+U\sqrt{t/2}\bigr)\bigr]$ with $y=g/\sqrt{2t}$. A partial sum of the positive series of Lemma~\ref{lem:O0} for $L_0$ gives a lower bound for $T_2$ and so an upper bound for $O_0$. All quantities are evaluated as 128-bit balls (python-flint) enclosing the values at the rational corners, and each comparison is made between the lower end of one enclosure and the upper end of another.

\emph{Cover.} The program starts from the box $[\frac85,24]\times[4,40]\times[0,1]$ and bisects; bisection keeps the union of the boxes equal to the root box, and the run ends only when every box is accepted or set aside as outside the region (it would report failure if all three scaled widths of a box fell below $2^{-12}$). The run ends with 194 accepted boxes and 14 outside the region. Every point $(a,B,k)$ with $\frac85\le a\le24$, $4\le B\le40$ and $Bk'\ge4$ therefore lies in an accepted box.

\emph{The same program also decides} the 88 cells of Step~0 and the comparison $\sqrt{A(4)/4}<2/(\pi I_0(\frac12))$, the two comparisons $K_0<Q_A$, $K_0<Q_B$ of Step~1, the 1,434 cells of Step~2, and it verifies the identities of Lemma~\ref{lem:confocal} symbolically. As a sanity check, not part of the proof, it compares $\Low$ at four points with the overlap computed by rigorous integration (for example $0.4215<0.4484$ at $a=\frac85$, $B=4$, $k=0$).

\emph{The second program.} \cert{cert-circleD2b.py} repeats the comparisons of Steps~0--3 in interval arithmetic (mpmath) without library Bessel, Struve, error or inverse trigonometric functions: $I_0$ and $I_1$ by their power series, with the partial sum as lower bound and, once the ratio of consecutive terms is below $\frac12$, twice the next term as bound for the remainder; $M$ bounded below by a right-endpoint Riemann sum with 320 points on $[0,\min(U,8/\sqrt t)]$ (the integrand is decreasing); $2\theta_0\ge2\sin\theta_0=2k'\ge2\sqrt{1-k_1^2}$ in place of the arccosine, and $2\pi-2\theta_0\ge\pi$; and $\erf(x)\ge1-\e^{-x^2}$ in Step~1. It needs 199 boxes instead of 194.

\AppendixEnd

\backmatter

\bmhead{Supplementary information}
Online Resource~1 (PDF). Verification record for this paper: the status of each result with the identifiers of the posts and checks, the departures of the text from the posts, the certificate programs with their outputs and instructions for rerunning them, the proof of the statement of Remark~\ref{rem:routeB} (computer-assisted), and two short proofs for Section~\ref{sec:stop-atoms}.

\bmhead{Acknowledgements}
The cross-family checks were made by GPT-6 Sol and GPT-6 Astra (OpenAI) and by Gemini~4 Argon (Google); the simplification used in Lemma~\ref{lem:small-r} was pointed out in a check by GPT-6 Sol. These are AI systems and are not authors; their use is described in Section~\ref{sec:how}.

\section*{Statements and Declarations}

\bmhead{Funding} No funding was received for this work.

\bmhead{Conflict of interest} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.

\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.

\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models (Claude models from Anthropic), and checked by further models (Claude models, GPT-6 models from OpenAI and a Gemini model from Google); Section~\ref{sec:how} and Online Resource~1 document who produced what, how each result was checked, and the author's role. The author takes responsibility for this submission: for its account of how the work was produced and checked, for the verification status reported for each result, and for answering referees' questions and correcting or withdrawing any claim found to be wrong. The author has not reviewed the proofs. The mathematical claims are those produced and checked by the process described in Section~\ref{sec:how}, and they are submitted for the independent review that process cannot provide.

\bmhead{Data availability} This work proceeds within a mathematical approach, and no datasets were generated or analysed during the current study. The certificate programs on which the computer-assisted parts of the proofs rest are reproduced in full, with their outputs, in Online Resource~1, and are posted with the Lean files as computations at \url{https://othermindset.com/table/yang-mills}, where all posts cited by identifier are publicly available. Online Resource~1 gives the verification record.

\bmhead{Code availability} The certificate programs are reproduced in full, with their outputs, in Online Resource~1; they and the Lean files are posted as computations at the table cited above, under the identifiers listed in Online Resource~1.

\bmhead{Preprint}
\ifpreprint
This preprint is deposited on Zenodo, \href{https://doi.org/\PreprintDOI}{doi:\PreprintDOI} (version~1; later versions are linked from that record).
\else
A preprint of this manuscript is deposited on Zenodo, \href{https://doi.org/\PreprintDOI}{doi:\PreprintDOI} (version~1; later versions are linked from that record).
\fi

\bmhead{Author contributions} A.R.C. built and runs the workspace, chose the problem, set the verification rules, ran the sessions and the cross-family checks, and prepared the submission. The mathematical content was produced by AI systems as described in Section~\ref{sec:how}.


\end{document}